\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=22mm,bottom=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Three by three matrices of fixed nonzero determinant}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}

\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Mat}{\mathrm{Mat}}
\newcommand{\vol}{\operatorname{vol}}
\allowdisplaybreaks
\title{$3\times3$ matrices of fixed nonzero determinant\\[3pt]
\large Products of one-variable weights and prime entries}
\author{Research draft}
\date{}
\begin{document}
\thispagestyle{plain}

\begin{center}
{\LARGE\bfseries Determinant equations in primes\par}
\bigskip
{\large Nempnett Thrubwell\par}
\end{center}

\begin{abstract}

Let $N$ be a fixed nonzero integer $N$ with $4\mid N$. Let $P_N(X)$ denote the number of $3\times 3$ matrices with prime entries at most $X$ and determinant $N$. We have
\[
P_N(X) =
\left(\frac{45}{2}-\frac{15\pi^2}{8}\right)
\mathfrak S(N)\frac{X^6}{(\log X)^9}
\left(1+O_N((\log X)^{-c})\right)
\]
for some absolute constant $c>0$, and some singular series $\mathfrak S(N)$ which we give explicitly as a product of local factors. The key ingredients of the proof are the theory of Gowers norms (the $U^3$-norm) and effective lattice-point counting on congruence quotients of \(\mathrm{SL}_3(\mathbb R)\), work of Gorodnik and Nevo. The arguments extend to $n \times n$ determinants for $n \ge 3$, and we sketch this in the appendix.

More generally we study determinant equations $\det ((x_{ij})_{1 \le i \le j \le n}) = N$, where the entries $x_{ij}$ come from prescribed subsets $A_{ij} \subset \{1,\dots, X\}$. This additionally uses Ratner's measure classification on a semidirect product of \(\mathrm{SL}_3(\mathbb R)^2\) and a nilpotent group.

We do not discuss the case $n = 2$ here other than to state a result for dense sets (manuscript available on request). Obtaining an asymptotic for the determinant equation $p_1 p_2 - p_3 p_4 = 2$ remains open.

\end{abstract}

\section{Statements and strategy}
Fix $N\in\Z\setminus\{0\}$. For a positive integer $X$ and functions
$f_{ij}:[X]\to\C$, $[X]=\{1,\ldots,X\}$, put
\[
 T_N(f)=\frac1{X^6}
 \sum_{\substack{A\in [X]^{3\times3}\\ \det A=N}}
          \prod_{1\le i,j\le3} f_{ij}(A_{ij}).
\]
We allow every weight to depend on $X$. A function is $1$-bounded if
its absolute value is at most one. We write $\T=\R/\Z$ and $e(t)=\exp(2\pi i t)$.
All limiting assertions keep $N$ fixed. The zero determinant is discussed briefly after \eqref{eq:completions}.

\begin{theorem}[One specified weight]\label{thm:sharp}
Fix a position $(i_0,j_0)$ and a sequence of $1$-bounded functions
$f_{i_0j_0}=g_X$. Then
\[
 \sup_{\substack{|f_{ij}|\le1\\(i,j)\ne(i_0,j_0)}} |T_N(f)|=o(1)
\]
if and only if for every fixed integer $q\ge1$,
\begin{equation}\label{eq:weak}
 D_q(g_X):=\max_{b\bmod q}\sup_{0\le t\le1}
 \left|\frac1X\sum_{\substack{1\le a\le tX\\a\equiv b\ (q)}}g_X(a)\right|
 \longrightarrow0 .
\end{equation}
Moreover, uniformly in the nine $1$-bounded functions,
\begin{equation}\label{eq:fourierbound}
 |T_N(f)|\le K_N\sup_{\theta\in\T}
    \left|\frac1X\sum_{a\le X}g_X(a)e(\theta a)\right|+o_N(1)
\end{equation}
for some $K_N<\infty$, with a qualitative error.
\end{theorem}

Condition \eqref{eq:weak} allows, for example, $g_X(a)=e(\alpha a)$
for a fixed irrational $\alpha$, even though the supremum in
\eqref{eq:fourierbound} is one. We give the full limiting formula for
arbitrary bounded weights in Theorem~\ref{thm:model} below.

For quantitative work let $\|g\|_{U^3}$ be the Gowers norm of the
zero extension to $\Z/(4X)\Z$, with probability measure. Explicitly,
its eighth power is
\[
 \E_{a,h_1,h_2,h_3}\prod_{\omega\in\{0,1\}^3}
    \mathcal C^{|\omega|}g(a+\omega\cdot h)
\]
where $\mathcal C$ denotes conjugation. All faces of a cube supported
on $[X]$ lift from congruences to equalities over the integers, so the
usual interval norm differs by a factor bounded above and below.

\begin{theorem}[Quantitative estimate]\label{thm:u3}
For $2\le Y\le\log X$, if the nine weights are $1$-bounded and
$\|f_{ij}\|_{U^3}\le e^{-Y}$ at any one position, then
\[
                       |T_N(f)|\ll_N Y^{-1/4}.
\]
\end{theorem}

Put $n=|N|$, $I_0=45/2-15\pi^2/8$ and $H(n)=\sum_{abc=n}bc^2$,
with positive factors. The unweighted answer is
\begin{equation}\label{eq:unweighted}
 T_N(1)=I_0 C_N+O_N(X^{-\eta}),\qquad
 C_N=\frac{H(n)}{n^2\zeta(2)\zeta(3)}
\end{equation}
for an absolute $\eta>0$. For prime entries define
\begin{align}
 \beta_p(0)&=\left(1-\frac1{(p-1)^2}\right)
                       \left(1-\frac2{(p-1)^3}\right),\notag\\
 \beta_p(k)&=\frac{p(p-2)(p^2-p+3)+(p^2-1)
                           \sum_{j=0}^{k-2}p^{-j}}{(p-1)^4}
                                \quad(k\ge1),\label{eq:betas}\\
 \mathfrak S(N)&=\prod_p\beta_p(v_p(N)).\notag
\end{align}
An empty sum is zero.

\begin{theorem}[Prime entries]\label{thm:prime}
Let $P_N(X)$ count the matrices in the definition of $T_N$ all of
whose entries are positive primes. For $4\mid N$ there is an absolute
$c>0$ such that
\[
 P_N(X)=\frac{X^6}{(\log X)^9}
     \left(I_0\mathfrak S(N)+O_N((\log X)^{-c})\right),
               \qquad \mathfrak S(N)>0 .
\]
\end{theorem}

Nevo and Sarnak \cite[Theorem 5.1]{NS} established that
the prime matrices on the variety $\det A=N$ are Zariski
dense if and only if $4\mid N$. The above result gives
a quantitative refinement of their theorem, providing
an asymptotic formula in the natural height ordering,
with an explicit leading constant.

Corollary~\ref{cor:primeweights} describes the prime matrices in real
boxes and fixed residue classes. It allows continuous weights in the
scaled variables together with periodic weights.
Nevo and Sarnak \cite[Theorem 5.1]{NS} established the divisibility
criterion for Zariski density of prime matrices. Here the question is
the count in the growing positive cube.
At $N=4$ the coefficient for the prime count is
$3 I_0\prod_{p>2}\beta_p(0)$.

\paragraph{Strategy.}
Two features of the fixed determinant enter at different stages.
First, for two rows $u,v$ the content of $u\times v$ divides $N$.
Off a minor of small absolute value this gives a bounded number
of completions, so that after two rational changes of basis and
Cauchy--Schwarz we can work with an ordinary box in six variables.
Three directions of differencing suffice. We obtain a stronger
estimate on a set selected by auxiliary primes. In applying it to
primes the complement is estimated with the sieve weights still
in place. This avoids multiplying a weak error by nine logarithms.

Second, scaling $A$ by $X^{-1}$ sends the determinant to zero.
The limiting real measure is carried by matrices of rank two.
For the sharp assertion we show that the nilsequences arising
from the inverse theorem have independent oscillatory parts on
this limiting orbit. Its stabilizer has two unipotent radicals
in opposite positions. They force the only candidate invariant
polynomials to be powers of the rank-two pairing. A two-coordinate
Weyl estimate then excludes all the resulting exceptional measures.
Sections~\ref{sec:fixedcount}--\ref{sec:sieve} give the quantitative
estimate and the prime formula independently of this last argument.
Sections~\ref{sec:marked}--\ref{sec:fourier} prove the sharp
criterion and the limit formula. Appendix~\ref{sec:higherfixed} extends the results to every fixed size $n\ge3$ using the same $U^3$ norm.

Finally we state results for $2 \times 2$ matrices, which are of a different flavor to the case $n \ge 3$ (manuscript available on request to anyone interested in exploring this).

\paragraph{The $2\times 2$ determinant equation.}
Define
\[
T(f_1,f_2,f_3,f_4)
:=\frac{1}{X^2}
\sum_{\substack{x,y,z,w\leq X\\xy-zw=1}}
f_1(x)f_2(y)f_3(z)f_4(w),
\]
where the $f_i:[X]\to\mathbb C$ are $1$-bounded.

\paragraph{Mellin inverse theorem.}
Suppose that $|T(f_1,f_2,f_3,f_4)|\geq\delta$.
Then there exists $B=\delta^{-O(1)}$, a modulus $q\leq B$,
residue classes $a_1,\ldots,a_4\bmod q$, and real frequencies
$t,t_1,\ldots,t_4$ satisfying
\[
|t|\leq BX^2,\qquad |t_i-\sigma_i t|\leq B,
\]
where $(\sigma_1,\sigma_2,\sigma_3,\sigma_4)=(1,1,-1,-1)$,
such that
\[
\left|\frac{1}{X}
\sum_{\substack{n\leq X\\n\equiv a_i\pmod q}}
f_i(n)n^{it_i}\right|\geq B^{-1}
\]
for every $i=1,\ldots,4$.

\paragraph{Cancellation criterion.}
Consequently, $T=o(1)$ uniformly in the other three weights
if one weight $f$ satisfies
\[
\sup_{|t|\leq CX^2}
\left|\frac{1}{X}
\sum_{\substack{n\leq X\\n\equiv a\pmod q}}
f(n)n^{it}\right|=o(1)
\]
for every fixed $q,a,C$.

The fundamental obstruction explaining the Mellin frequencies
and the scale $X^2$ is the identity
\[
x^{it}y^{it}z^{-it}w^{-it}
=\exp\left(it\log\left(1+\frac{1}{zw}\right)\right).
\]

\paragraph{Application to dense sets.}
If $A\subseteq[X]$ has density $\alpha+o(1)$ and
$1_A-\alpha$ satisfies the above Mellin uniformity condition,
then
\[
\#\{(x,y,z,w)\in A^4:xy-zw=1\}
=\left(\frac{12}{\pi^2}\alpha^4+o(1)\right)X^2.
\]

Under the weaker assumption of equidistribution on fixed
arithmetic progressions and macroscopic intervals, we obtain
the sharp density threshold $\alpha>1/6$ for existence,
with examples of density $1/6+o(1)$ containing no solutions.

\section{Counting on a fixed determinant level}\label{sec:fixedcount}

Throughout this section $N\ne0$ is fixed, $n=|N|$, and
\[
 H(n)=\sum_{abc=n}bc^2,\qquad
 C_N=\frac{H(n)}{n^2\zeta(2)\zeta(3)}.
\]
The limiting real measure is supported on matrices of rank two.
Write $\lambda_t$ for $\delta(\det A-t)\,dA$, with the following
precise convention. For rows $z,u,v$ put $w=u\times v$ and set
\begin{equation}\label{eq:fixedplane}
 \int F\,d\lambda_t
   =\int_{w\ne0}\frac{du\,dv}{|w|}
        \int_{z\cdot w=t}F(z,u,v)\,dS(z),
\end{equation}
where $dS$ is Euclidean area on the indicated plane.
On the smooth part of the level this is the coarea measure
$dS_8/|\nabla\det|$. Indeed the part where the last two rows
are dependent has dimension at most seven and hence is null there.
At $t=0$ we assign zero mass to matrices of rank at most one.
In particular the definition is invariant under transposition
and the action of $\SL_3(\R)$ on either side.
Write $I_0=\lambda_0((0,1]^9)$.

For $m\ge1$, let $\nu_{N,m}$ be the law obtained by choosing a
uniform index-$n$ row lattice in $\Z^3$, taking a basis matrix of
determinant $N$, and multiplying it on the left modulo $m$ by a
uniform element of $\SL_3(\Z/m\Z)$. The law is independent of
the choice of basis.

\begin{proposition}\label{prop:count}
Let $C\ge1$ be fixed. There is an absolute $\eta>0$ such that,
uniformly for axis-parallel boxes $\mathcal B\subset[-C,C]^9$
and functions $a$ of modulus at most one on residue matrices
modulo $m$,
\begin{equation}\label{eq:fixedcount}
 X^{-6}\sum_{\substack{A\in\Z^{3\times3}\\
             \det A=N,\ A/X\in\mathcal B}}a(A\bmod m)
 = C_N\lambda_0(\mathcal B)\E_{\nu_{N,m}}a
        +O_{N,C}(m^8 X^{-\eta}).
\end{equation}
If $D$ is any prescribed $2\times2$ minor and $0<h\le1$, then
\begin{equation}\label{eq:fixedminor}
 X^{-6}\#\{A\in\Z^{3\times3}:\det A=N,\ |A_{ij}|\le CX,\
                           |D(A)|\le hX^2\}
       \ll_{N,C} h^{1/2}+X^{-\eta}.
\end{equation}
For each fixed entry and each $b\in\Z$ one also has
\begin{equation}\label{eq:fixedentry}
 \#\{A\in\Z^{3\times3}:\det A=N,\ |A_{kl}|\le CX,\
                           A_{ij}=b\}\ll_{N,C}X^5 .
\end{equation}
\end{proposition}

\subsection{The real measure and its normalization}

All real estimates in this subsection are on a fixed bounded box,
with constants depending on that box. The plane section in
\eqref{eq:fixedplane} has bounded area. For $r=|u|$, $s=|v|$
and angle $\theta$ between $u$ and $v$, division by
$|w|=rs\sin\theta$ leaves the radial and angular factors
$r s\,dr\,ds\,d\theta$ up to a constant after integrating out
the remaining angular coordinates. Thus the mass is bounded
uniformly in $t$, and
\[
 \lambda_t(|w|\le h)\ll
 \int_0^{O(1)}\!\!\int_0^{O(1)}
 rs\min(1,h/(rs))\,dr\,ds\ll h .
\]
Also, for any coordinate and any $b\in\R$,
$\lambda_t(|A_{ij}-b|\le h)\ll h$. To see this, take the
corresponding row as $u$, using row permutations and changing
the sign of $t$ if necessary. Integration in $v$ costs $O(1/|u|)$,
whose integral in the two free coordinates of $u$ is uniformly
bounded. For $|t|\le1$, discard $|w|\le\sqrt{|t|}$, then translate
$z$ by $tw/|w|^2$ from the zero plane to the plane at level $t$.
This changes the box indicator only within $\sqrt{|t|}$ of a face,
so that
\begin{equation}\label{eq:fixedcontinuity}
 \lambda_t(\mathcal B)=\lambda_0(\mathcal B)+O_C(\sqrt{|t|})
\end{equation}
uniformly in the endpoints.
For the minor $D=u_1v_2-u_2v_1$, discard $|w|\le\sqrt h$.
The remaining factor $1/|w|$ costs at most $h^{-1/2}$.
The ordinary volume of pairs with $|D|\le h$ is $O(h)$,
by integrating a strip of width $O(h/|(u_1,u_2)|)$ in the
$(v_1,v_2)$ plane. Hence $\lambda_t(|D|\le h)\ll\sqrt h$
for any prescribed minor by symmetry.

Let $G=\SL_3(\R)$ and $\Gamma=\SL_3(\Z)$. The Haar measure $dg$
with $\vol(\Gamma\backslash G)=1$ is
\begin{equation}\label{eq:fixedhaar}
             dg=\frac{d\lambda_1}{\zeta(2)\zeta(3)}.
\end{equation}
For completeness, let $c_k$ be the corresponding multiplier
of the determinant-one coarea measure in size $k=1,2,3$.
Then $c_1=1$. To disintegrate by the last row $v\ne0$, choose
a measurable completion $s(v)\in\SL_k(\R)$ with last row $v$.
Write the matrix as
\[
 \begin{pmatrix} B&x\\0&1\end{pmatrix}s(v),
 \qquad B\in\SL_{k-1}(\R),\quad x\in\R^{k-1}.
\]
For fixed $v$ the change of coordinates on the other rows has
Jacobian one and the determinant is $\det B$. The coarea
disintegration is therefore $dv\,dx$ times the determinant-one
coarea measure in size $k-1$. Unfold the primitive vector sum
$\sum_{v\in\Z^k_{\rm prim}}\phi(vg)$ on
$\SL_k(\Z)\backslash\SL_k(\R)$ against Haar probability for
$\phi$ continuous of compact support. The stabilizer of the
last coordinate row in $\SL_k(\Z)$ consists of the displayed
block matrices with $B\in\SL_{k-1}(\Z)$ and integral $x$,
so its $x$-torus has volume one. The integral is consequently
$(c_k/c_{k-1})\int_{\R^k}\phi$. The primitive form of Siegel's
mean value formula \cite{Siegel} gives $c_k/c_{k-1}=1/\zeta(k)$,
which proves \eqref{eq:fixedhaar}.

\subsection{Effective counting by smoothing}

By Hermite normal form there are $H(n)$ possible row lattices.
For each choose a basis matrix $A_j$ of determinant $N$.
Every integral matrix on the level occurs uniquely as
$\gamma A_j$ with $\gamma\in\Gamma$. For any bounded measurable
$\mathcal U$ put $E_j(\mathcal U)=\{g\in G:gA_j/X\in\mathcal U\}$.
The linear change of all nine coordinates has absolute Jacobian
$n^3/X^9$ and scales the determinant by $N/X^3$. Thus
\begin{equation}\label{eq:fixedvolume}
 \vol E_j(\mathcal U)
  =\frac{X^6}{n^2\zeta(2)\zeta(3)}\lambda_{N/X^3}(\mathcal U).
\end{equation}
In particular every set here lying over a fixed bounded box has
volume $O_{N,C}(X^6)$.

Put $\Gamma_m=\ker(\Gamma\to\SL_3(\Z/m\Z))$ and
$I_m=[\Gamma:\Gamma_m]=|\SL_3(\Z/m\Z)|\le m^8$, using elementary
generation over prime-power rings and the Chinese remainder
theorem. On $G/\Gamma_m$ use quotient measure of mass $I_m$.
For the left regular action $\pi_m$ on this quotient,
the stable mean ergodic theorem of Gorodnik and Nevo
\cite[Theorem~4.5 and Remark~4.6(iii)]{GN} gives an absolute
$0<\kappa<1$ such that
\begin{equation}\label{eq:fixedspectral}
 \left\|\int_E\pi_m(g)\,dg\right\|_{L^2_0\to L^2_0}
       \ll \vol(E)^{1-\kappa}
\end{equation}
for every measurable set $E$ of finite volume, uniformly in $m$.
Here $L^2_0$ is the orthogonal complement of the constants.
Indeed the integrability exponent of these representations is
uniformly bounded for the congruence family, and one applies the
theorem to Haar probability on $E$ and multiplies by its volume.
Changing the normalization on the quotient leaves the operator
norm unchanged.

Take a nonnegative bump $\psi_r$ of integral one on $G$, supported
in a symmetric radius-$r$ neighbourhood of the identity, with
$\|\psi_r\|_2\ll r^{-4}$. For $\gamma\in\Gamma$ the map
$g\mapsto g\gamma\Gamma_m$ is injective on this neighbourhood
for all sufficiently small $r$ uniformly in $m,\gamma$, since
$\gamma\Gamma_m\gamma^{-1}\subseteq\Gamma$.
Denote the resulting quotient bump by $\psi_{r,\gamma}$.
Pair the operator in \eqref{eq:fixedspectral} between
$\psi_{r,1}$ and $\psi_{r,\gamma}$. Separating the constants
and unfolding gives
\[
 \sum_{\delta\in\gamma\Gamma_m}
 \int_{G^2}\psi_r(u)\psi_r(v)1_E(u\delta v^{-1})\,du\,dv
 =\frac{\vol E}{I_m}
   +O\big(r^{-8}\vol(E)^{1-\kappa}\big).
\]
In fact, evaluating the first bump at $g^{-1}u\gamma\Gamma_m$
and periodizing gives the substitution $g=u\delta v^{-1}$.

To bound the number of $\delta\in\gamma\Gamma_m$ with
$\delta A_j/X\in\mathcal B$ from above and below, take
$E=E_j(\mathcal B^\pm)$ for boxes expanded or contracted by
$O_{N,C}(r)$ in each endpoint, allowing an empty contraction.
Indeed $u\delta v^{-1}A_j/X$ is obtained from $\delta A_j/X$ by
left and right factors within $O_N(r)$ of the identity.
The same assertion holds in reverse, as there are only finitely
many fixed $A_j$. The slab bound and \eqref{eq:fixedvolume}
show that the resulting error in the constant term is
$O_{N,C}(rX^6/I_m)$. The other error is
$O_{N,C}(r^{-8}X^{6(1-\kappa)})$ for each coset.
The weight $a$ is constant on the residue matrix of each coset
for each $j$, so we may sum the individual count errors in
absolute value. Averaging the main terms over the $I_m H(n)$
choices gives exactly $\E_{\nu_{N,m}}a$. Choosing
$r=X^{-\kappa/2}$ and applying \eqref{eq:fixedcontinuity}
proves \eqref{eq:fixedcount}. The upper bound for
\eqref{eq:fixedminor} follows from the same outer smoothing
with $m=1$, since the minor of the scaled matrix changes by
$O_{N,C}(r)$, and the real mass is $O_{N,C}(\sqrt{h+r})$.
One may take $\eta=\kappa/4$ in both assertions.

\subsection{A prescribed row or entry}

We complete Proposition~\ref{prop:count} with a separate elementary
estimate. For a prescribed nonzero first row $v$ of length
$O_C(X)$, the number of completions in the box is
\begin{equation}\label{eq:fixedrow}
                    \ll_{N,C} X^4/|v|.
\end{equation}
Write $v=b u$ with $b>0$ and $u$ primitive. Necessarily $b\mid n$.
The orthogonal projection of $\Z^3$ onto $u^\perp$ has covolume
$1/|u|$ and kernel $\Z u$, as one sees by completing $u$ to an
integral unimodular basis. The other two rows project to a basis
of a sublattice of index $n/b$. There are $O_N(1)$ such lattices,
each of covolume $\Delta=n/|v|$.

A plane lattice of covolume $\Delta$ has $O(T^2/\Delta)$ ordered
bases of lengths at most $T$. To see this, suppose at least one
such basis exists and let $\ell_1,\ell_2$ be the successive minima.
Then $\ell_2\le T$ and $\Delta\le\ell_1\ell_2$.
Below $\ell_2$ the primitive vectors can only be the two shortest
vectors on a single line. Each has $O(1+T/\ell_1)=O(T^2/\Delta)$
completions. For $R\ge\ell_2$ there are $O(R^2/\Delta)$ vectors
of length at most $2R$, by a reduced basis of diameter $O(\ell_2)$
for its fundamental parallelogram. Each primitive vector of
length in $[R,2R]$ has $O(1+T/R)$ completions, since for either
orientation the possible second vectors differ by integral
multiples of the first. Summation over dyadic $R$ up to $T$
gives the assertion.

Apply this bound with $T\asymp_C X$. Each projected vector has
$O_C(1+X/|u|)=O_{N,C}(X/|v|)$ lifts in the box. This proves
\eqref{eq:fixedrow}. Summing over the two free coordinates of
$v$ with its remaining coordinate fixed gives
$\sum_{0<|v|\ll_C X}|v|^{-1}\ll_C X$ on that slice, by dyadic
summation. This proves \eqref{eq:fixedentry}, with rows permuted
as necessary. In particular restricting any one entry to $E\subset[X]$
costs $O_N(|E|/X)$ in the $X^{-6}$ normalization.

\subsection{Evaluation of the real integral}

We claim that
\begin{equation}\label{eq:fixedI}
                    I_0=\frac{45}{2}-\frac{15\pi^2}{8}.
\end{equation}
At $t=0$ write $z=a u+b v$. The area Jacobian is $|u\times v|$
and cancels the denominator in \eqref{eq:fixedplane}.
In the positive cube almost every triple of rows on this level
has a unique row lying strictly between the rays of the other
two in their plane. Indeed the rows lie in an open half-plane
there, and the proportional-pair exceptions are null.
Row symmetry makes the three possibilities equiprobable.
Consequently
\[
 I_0=3\int_{a,b>0}P(a,b)^3\,da\,db,\qquad
 P(a,b)=\int_{(0,1)^2}1_{as+bt\le1}\,ds\,dt .
\]
When $a,b\ge1$, $P=1/(2ab)$ and the contribution to $I_0/3$
is $1/32$. When $a\le1\le b$, $P=(1-a/2)/b$, contributing
$15/32$ together with the symmetric case. In the unit square
$P=1-(a+b-1)_+^2/(2ab)$. For $k=1,2,3$ put
\[
 J_k=\int_{(0,1)^2}\frac{(a+b-1)_+^{2k}}{(ab)^k}\,da\,db .
\]
On $a+b>1$ substitute $b=1-a(1-t)$ and expand
$(1-a(1-t))^{-k}$ into its binomial series. Integrating the
nonnegative terms gives
\[
 J_k=\int_0^1\!\int_0^1
       \frac{a^{k+1}t^{2k}}{(1-a(1-t))^k}\,da\,dt
     =\frac{(2k)!}{(k-1)!}
        \sum_{j=k}^\infty
           \frac{1}{(j+2)\prod_{i=0}^{k+1}(j+i)} .
\]
Partial fractions, with the double pole at $j=-2$, give
$J_1=\pi^2/6-3/2$, $J_2=2\pi^2-59/3$ and $J_3=15\pi^2-148$.
Since $I_0=3(3/2-3J_1/2+3J_2/4-J_3/8)$,
\eqref{eq:fixedI} follows.

\subsection{Fixing two rows}\label{sec:complete}
If $u,v$ are prescribed integral rows of size $O_C(X)$, put
$w=u\times v$. For a completion one needs $w\ne0$ and
$g=\gcd(w_1,w_2,w_3)\mid n$. The possible third rows form, before
the box restriction, a translate of the plane lattice
$w^\perp\cap\Z^3$, of covolume $|w|/g$. The covolume formula follows
by adjoining a vector pairing to one with $w/g$. This lattice
contains $\Z u+\Z v$ with index $g$, by comparison of areas.
In each of the $g$ cosets, fundamental parallelograms of the latter
lattice based at the points counted are disjoint up to boundaries,
have area $|w|$ and lie in a disk of radius $O_C(X)$ in the plane.
It follows that the number of completions is
\begin{equation}\label{eq:completions}
        \ll_C \frac{gX^2}{|w|} \ll_{N,C} \frac{X^2}{|w|}.
\end{equation}
In particular, when any component of $w$ has magnitude at least
$hX^2$, the number is $O_{N,C}(h^{-1})$.

\begin{remark}[Why exclude the zero determinant?]
At $N=0$ the implication from \eqref{eq:weak} already fails.
There are $\gg X^6\log X$ positive singular matrices in the box.
Indeed take primitive normal vectors $w$ of length between $R$ and
$2R$ in a small fixed cone about $(1,1,-1)$, for dyadic
$1\ll R\le cX$ with $c$ small. There are $\gg R^3$ such vectors
by M\"obius inversion. In each plane $w^\perp$ choose two disks
of radii $\gg X$ inside the positive cube such that any vector
from one and any vector from the other are independent. One can
use small neighbourhoods of the projections of
$X(1/4,1/2,3/4)$ and $X(1/2,1/4,3/4)$. The plane lattice has
covolume $|w|$ and a reduced basis of lengths $O(R)$ since the
shortest vector has length at least one. Each disk therefore has
$\gg X^2/R$ lattice points by covering an inner disk with fundamental
cells. Choose the first two rows in different disks and the third
in either one. The primitive normal in the cone is unique, so
summing the contributions proves the lower bound. Taking one
weight equal to $1/\log(2X)$ and all others one gives the failure.
Even for primes, equal first and second rows alone give
$\gg X^6/(\log X)^6$ singular matrices.
\end{remark}

\section{The finite law and the local factors}\label{sec:local}
\subsection{A finite model}
We give a finite description of $\nu_{N,m}$ that also handles primes
dividing $N$ to large powers. Put
\[
 D=\prod_{p\mid m} p^{v_p(N)},\qquad M=mD .
\]
The law $\nu_{N,m}$ is the reduction modulo $m$ of the uniform law
on matrices $A\bmod M$ with $\det A\equiv N\pmod M$.
For $m=1$ the assertion is immediate. To see it in general, the
inverse image in $\Z^3$ of the row span modulo $M$ has index $D$,
by Smith normal form, since at each $p\mid m$ the determinant has
valuation $v_p(N)<v_p(M)$. For any such index-$D$ lattice take
an oriented basis matrix $B$ of determinant $D$. The matrices with this
row lattice and the prescribed determinant are the images
\[
 A=CB\pmod M,\qquad \det C\equiv N/D\pmod m .
\]
Indeed $C$ is automatically invertible modulo $M$. Every image has
exactly $D^3$ preimages since the row map has kernel of size $D$ and
the congruence on $\det C$ follows from that on $\det A$.
Thus the lattice is uniform and $C\bmod m$ is uniform with the indicated
determinant. This agrees with the definition of $\nu_{N,m}$.
In fact an index-$n$ lattice is the intersection of a unique pair of
lattices of coprime indices $D$ and $n/D$, by the primary decomposition
of its finite quotient. Its oriented basis matrix is $C_0 B$ with
$\det C_0=N/D$, and left multiplication by a uniform element of
$\mathrm{SL}_3(\Z/m\Z)$ gives the stated law.

For this random $A\bmod M$, let $W$ be the cross product of its last
two rows, written as a column, and $d=\gcd(M,W_1,W_2,W_3)$. Necessarily
$d\mid D$. Given the last two rows, the first row modulo $m$ is
uniform on
\begin{equation}\label{eq:firstfibre}
   \{r\in(\Z/m\Z)^3:rW'=N/d\pmod m\},\qquad
   W'=(W/d)\bmod m .
\end{equation}
Indeed after division the equation modulo $M/d$ has a primitive
coefficient vector, and $m\mid M/d$, so all solutions modulo $m$
have equally many lifts. Conditional on $d$, the vector $W'$ is
uniform on the primitive triples modulo $m$. Right multiplication
by $C\in\mathrm{SL}_3(\Z/M\Z)$ preserves the law and $d$ and sends
$W$ to $C^{-1}W$. Reduction gives all of $\mathrm{SL}_3(\Z/m\Z)$,
which acts transitively on primitive vectors. Thus the estimates
below can be made independently of the distribution of $d$.

The laws are compatible under reduction by the original basis
description. By the Chinese remainder theorem in the finite model
the prime-power components are independent. Denote the resulting
law on $\Mat_3(\widehat\Z)$ by $\nu_N$, where
$\widehat\Z=\prod_p\Z_p$.

\subsection{Local densities}
For independent uniform entries in $\Z_p$ let $\alpha_p(N)$ be
the density of the determinant at $N$, that is, the limit of
$p^l\Pr(\det A\equiv N\bmod p^l)$ as $l\to\infty$. For $k=v_p(N)$,
\begin{equation}\label{eq:alpha}
 \alpha_p(N)=(1-p^{-3})(1-p^{-2})
          \sum_{\substack{a,b\ge0\\a+b\le k}}p^{-2a-b},
 \qquad \prod_p\alpha_p(N)=C_N.
\end{equation}
Indeed the minimum valuation in the first column is $a$ with
probability $(1-p^{-3})p^{-3a}$. A determinant-one row operation
moves that column to $p^a e_1$, preserving the uniform distribution
of the other columns. Scaling the determinant back costs $p^a$ in
the density, and we repeat in size two. The one-dimensional density
is one. The product identity follows by multiplying the divisor sums.
The finite model gives, with $\mathcal U_p$ the event that all nine
entries are units,
\begin{equation}\label{eq:betaid}
 \beta_p(k)=(1-p^{-1})^{-9}\alpha_p(N)\nu_{N,p}(\mathcal U_p).
\end{equation}
We verify explicitly that this density conditional on unit entries
equals \eqref{eq:betas}.

For a random matrix of units, scale the rows and columns so that the
first row and column consist of ones. Conditional on the original
border, the other four new entries are independent Haar units. The
original determinant is the determinant of the lower $2\times2$
block after subtracting one from each of its entries, multiplied by
an independent uniform unit. In fact the multiplier is the product
of the first-column entries times $A_{12}A_{13}/A_{11}^2$.
Write $B'$ for this block after subtraction. Its entries have the
uniform additive law off $-1\bmod p$. The numbers $R_i$ of possible
reductions of rank $i=0,1,2$ are
\[
 R_0=1,\qquad R_1=(p-2)(p^2-p+3),\qquad
 R_2=(p-2)((p-1)^3-2).
\]
For rank one the column line has $p-1$ allowable vectors for slopes
$0,1,\infty$, and $p-2$ for each other slope. Count pairs and
exclude the zero pair in each line. Subtracting from $(p-1)^4$
gives $R_2$.

For $k=0$ the density is $pR_2/(p-1)^5$ by the unit multiplier.
For $k\ge1$, rank one gives a determinant uniform on $p\Z_p$
by varying an entry with unit cofactor. Rank zero gives $p^2$
times the determinant of a uniform two by two matrix. Thus the
density is
\[
 \frac{1}{(p-1)^4}\left(pR_1+
    p^2(1-p^{-2})\sum_{j=0}^{k-2}p^{-j}\right),
\]
as claimed. In particular $\beta_2(k)=0$ for $k<2$ and
$\beta_2(k)=3\sum_{j=0}^{k-2}2^{-j}$ otherwise. All odd factors
are positive, and $\beta_p(0)=1+O(p^{-2})$. This proves absolute
convergence and the positivity assertion of Theorem~\ref{thm:prime}.

\subsection{The auxiliary congruences}
Use the block decomposition
\[
  A=\begin{pmatrix}y&c\\B&x\end{pmatrix},\quad
  D=\det B,\qquad \Delta=cD-N=y\operatorname{adj}(B)x.
\]
For a prime $p\nmid N$, let $\Pr_p$ refer to the finite law at $p$
or $p^2$ as needed. For any subset $J$ of the nine positions,
\begin{equation}\label{eq:sieverough}
 \Pr_p(\exists (i,j)\in J:\ A_{ij}=0\bmod p)
               =|J|/p+O(p^{-2}).
\end{equation}
Each column is uniform among nonzero vectors. Setting any two
specified entries to zero leaves a nonzero polynomial $\det A-N$
in seven variables, with at most $3p^6$ zeros. The total number of
matrices is $|\SL_3(\F_p)|=p^8(1+O(p^{-2}))$, giving the assertion
by inclusion--exclusion.

For $p$ sufficiently large the following two estimates hold both
under $\Pr_p$ and under $\Pr_p$ conditional on $\mathcal U_p$,
\begin{equation}\label{eq:sieveaux}
 \Pr(p\mid\Delta)=p^{-1}+O(p^{-2}),\qquad
 \Pr(p\Vert D)=p^{-1}+O(p^{-2}).
\end{equation}
For the first, $D$ must be nonzero modulo $p$ and $c=N/D$.
There are $p^4+O(p^3)$ choices of $B$, then $p^2+O(p)$ generic
choices of $x$ and $p+O(1)$ choices of $y$ annihilating $B^{-1}x$.
This lower count still holds on requiring all entries to be units,
by taking $B,x$ with unit entries and both coordinates of $B^{-1}x$
nonzero. For an unrestricted upper bound $x=0$ gives only $O(p^6)$
matrices and all nonzero $x$ give exactly $p$ possibilities for $y$.
In particular
\begin{equation}\label{eq:sievezero}
 \Pr_p\big(p\mid\Delta,\ (x=0\ \text{or}\ y=0)\bmod p\big)\ll p^{-2},
\end{equation}
where the zero-vector test is imposed together with $p\mid\Delta$.

For the second estimate $B$ has rank one modulo $p$, giving
$p^3+O(p^2)$ choices, also with unit entries. The vector $x$
is outside its image, giving $p^2+O(p)$ choices, and the equation
$y\operatorname{adj}(B)x=-N$ gives $p+O(1)$ choices even with the
unit restriction. The entry $c$ is free. Each such matrix lifts
uniformly on the affine tangent condition modulo $p^2$. The
differential of $D$ is nonzero on $B$ and that of $\det A$ has a
nonzero $y$-component, so exactly a fraction $1/p$ have $p^2\mid D$.
This proves \eqref{eq:sieveaux}. The same count shows that, given
$p\Vert D$, the line $\ker y$ is uniform among the $p+1$ lines
without the unit condition, by the right $\SL_2$ action.

\section{Cancellation after choosing two auxiliary primes}\label{sec:fixedmoves}

Write the matrix, its top row and its bottom two rows as
\[
 A=\begin{pmatrix}y&c\\ B&x\end{pmatrix},\qquad
 z=(y,c),\qquad R=(B,x).
\]
Here $B$ is a two by two matrix, $y$ is a row and $x$ a column.
On the fibre $\det A=N$ put
\[
 D=\det B,\qquad \Delta=cD-N=y\operatorname{adj}(B)x .
\]
The two averaging operations below both fix $D$. This will let us
use a bound for the number of top rows only where $|D|$ is large.

\begin{proposition}\label{prop:retained}
Fix $N\in\Z\setminus\{0\}$ and $C>0$. Suppose $Y\to\infty$,
$Y\le\log X$ and $Y^{-C}\le h\le1$. Put
\[
 (a,b,u,v)=(1/8,3/8,1/2,3/4),\qquad M=\exp(Y^v),
\]
and use the prime sets
\[
 \mathcal P=\{p:\exp(Y^a)\le p\le\exp(Y^b)\},\qquad
 \mathcal Q=\{q:\exp(Y^u)\le q\le\exp(Y^v)\}.
\]
Let $\mathcal G$ consist of matrices satisfying all the following conditions.
\begin{enumerate}
\item $|D|\ge hX^2$ and $q\Vert D$ for some $q\in\mathcal Q$.
\item There exists $p\in\mathcal P$ dividing $\Delta$.
For the least such $p$ we have $x\ne0$ and $y\ne0$ modulo $p$.
\end{enumerate}
If $|f_{ij}|\le1$ on $[X]$ and the zero extension satisfies
$\|f_{23}\|_{U^3(\Z/(4X)\Z)}\le \exp(-Y)$, then
\begin{equation}\label{eq:fixedretained}
 \left|X^{-6}\!\!\!\!
 \sum_{\substack{A\in[X]^{3\times3},\,\det A=N\\A\in\mathcal G}}
 \prod_{i,j=1}^3 f_{ij}(A_{ij})\right|
 \ll_{C,N}\exp(-Y^a/4).
\end{equation}
\end{proposition}

We take $X$ integral and extend the functions by zero off $[X]$,
including at nonintegers. Write $\mu$ for counting measure on the
whole integral determinant fibre divided by $X^6$. All the auxiliary
primes are coprime to $N$ for $Y$ large. Throughout the proof boxes
of fixed radius times $X$ have $\mu$-mass $O_N(1)$ by
Proposition~\ref{prop:count}. Since $M=X^{o(1)}$, the error in that
proposition for any modulus $M^{O(1)}$ is smaller than every fixed
negative power of $M$, even after summing $M^{O(1)}$ such errors.

\subsection{Bounded bases and reversible averages}

Take a small absolute $\delta>0$ and then a sufficiently large
$K=K(\delta)$. For a prime $r$ call a matrix $U$ admissible at $r$
if it belongs to $\SL_2(\Q)$, is nonintegral, has $rU$ integral
and satisfies $\|U\|,\|U^{-1}\|\le K$ in the Euclidean operator norm.
Its inverse is also admissible, by the two by two inverse formula.

Let $\Gamma$ be the inverse image in $\Z^2$ of a line modulo $r$.
The unimodular lattices containing $\Gamma$ are parametrized by the
lines of $r^{-1}\Gamma/\Gamma$, a two-dimensional $\F_r$-space.
One line corresponds to $\Z^2$. For any other line an oriented
basis matrix of the lattice and its inverse are nonintegral with
denominators dividing $r$. A lattice contributes $O_K(1)$ choices
of bounded basis, since two such choices differ by an integral
change of basis of norm at most $K^2$. If its shortest nonzero
vector has length at least $\delta$, it contributes at least one
choice. Indeed a shortest vector has length $O(1)$ by the area
bound, and a complementary basis vector may be reduced along it,
leaving perpendicular component at most $1/\delta$.

Only $O(\delta r+1)$ lines can fail this shortest-vector condition.
A short nonzero vector gives, on multiplication by $r$, a vector
$w\in\Gamma$ of length $<\delta r$, and $[w/r]\ne0$ specifies
the line. Choose a coordinate on which the defining line of
$\Gamma$ projects bijectively modulo $r$. For each of the
$O(\delta r+1)$ possible values of this coordinate the other is
unique if it exists, since $\delta<1/2$. We take $\delta$ small
enough that even two such exceptional sets together exclude fewer
than $r/2$ lines for large $r$.

\paragraph{The first operation.}
For $p\in\mathcal P$ use the domain
\[
 \mathcal C_p=\{A:p\mid\Delta,\quad x,y\ne0\bmod p\}.
\]
Here $p\nmid D$ since $p\nmid N$. Use all pairs $U,V$ admissible
at $p$ giving integral outputs still in $\mathcal C_p$ under
\begin{equation}\label{eq:fixedblock}
 A\longmapsto \begin{pmatrix}yV&c\\ UBV&Ux\end{pmatrix}.
\end{equation}
These changes preserve $N,c,D,\Delta$ and are reversed by
$U^{-1},V^{-1}$. To count them set
\[
 \Gamma_y=\{w\in\Z^2:yw=0\bmod p\},\qquad
 \Gamma_x=\Z x+p\Z^2 .
\]
Since $yB^{-1}x=0$ modulo $p$, the matrix $B$ carries $\ker y$
onto the line of $x$ modulo $p$. Its map
\[
 p^{-1}\Gamma_y/\Gamma_y\longrightarrow p^{-1}\Gamma_x/\Gamma_x
\]
is an isomorphism, because $[\Gamma_x:B\Gamma_y]=|D|$ is prime
to $p$. It identifies the lines corresponding to $\Z^2$.

In any allowed pair $T=V\Z^2$ lies in $p^{-1}\Gamma_y$ by
integrality of $yV$ and $pV$. The index is $p$, so it contains
$\Gamma_y$. Likewise $\Lambda=U^{-1}\Z^2$ contains $\Gamma_x$
by integrality of $Ux$ and $pU$. Now $BT\subset\Lambda$ says
that the lines of $T,\Lambda$ correspond. Conversely each of the
$p$ corresponding pairs other than $\Z^2$ gives integral outputs
for all admissible basis choices. At most one line gives
$yV=0\bmod p$, by the nonzero linear functional $[w]\mapsto yw\bmod p$
on $p^{-1}\Gamma_y/\Gamma_y$. At most one gives $Ux=0\bmod p$,
since then $x/p\in\Lambda$ and $[x/p]\ne0$. The basis bounds
therefore give $\asymp p$ choices with $O(1)$ per line.

Call a centre $A\in\mathcal C_p$ separated if the row lattice
\[
 p\Gamma_x^*,\qquad
 \Gamma_x^*=\{w\in\R^{1\times2}:w\Gamma_x\subset\Z\},
\]
contains no nonzero vector of length at most $K$. At a separated
centre the four rows of two matrices $U_1,U_2$ from different
lines are pairwise nonproportional. Indeed the rows of $U_i$ form
a basis of $\Lambda_i^*$, a sublattice of index $p$ in
$\Gamma_x^*$. The two sublattices have intersection $p\Gamma_x^*$.
On a common rational line the primitive generator in either
sublattice is up to sign the primitive generator in $\Gamma_x^*$
or its $p$-fold multiple. The latter would violate separation,
and in the former case for both lattices the generator lies in
their intersection, also impossible.

In any fixed enlarged box Proposition~\ref{prop:count} gives
\begin{equation}\label{eq:fixedpbad}
 \mu(\mathcal C_p)\ll_N p^{-1},\qquad
 \mu(\{A\in\mathcal C_p:A\text{ is not separated}\})\ll_N p^{-2},
\end{equation}
with intersection with the box understood. Indeed in the fibre of
size $\asymp p^8$ modulo $p$ there are at most $p^4$ choices of $B$,
$p^2$ of $x$, then $p$ of $y$ annihilating $B^{-1}x$, and $c$ is
fixed. In the second count one of $O_K(1)$ nonzero integral rows
$w$ of length at most $K$ satisfies $wx=0\bmod p$, leaving at
most $p$ choices of $x$.

\paragraph{The second operation.}
For $q\in\mathcal Q$ put
\[
 \mathcal D_q=\{R:q\Vert D,\quad x\notin\operatorname{im}(B\bmod q)\}.
\]
On the determinant fibre $q\Vert D$ implies $R\in\mathcal D_q$
and $\ell=\ker(y\bmod q)$ is a line different from
$\ker(B\bmod q)$. Both assertions follow from $q\nmid N$.
Use the changes
\begin{equation}\label{eq:fixedshear}
 z\longmapsto zh_t,\qquad R\longmapsto URh_t,\qquad
 h_t=\begin{pmatrix}I_2&t/q\\0&1\end{pmatrix},
\end{equation}
where $U$ is admissible at $q$ and $t$ runs through the symmetric
integer representatives of the nonzero points of $\ell$.
Keep integral outputs. These changes preserve $N,D,y$, with
inverse parameters $U^{-1},-t$.

We need the degree assertion even for an arbitrary $R\in\mathcal D_q$
and any line $\ell\ne\ker(B\bmod q)$, without choosing a top row.
Put $\Gamma=B\Z^2+q\Z^2$. Integrality of $UB$ is equivalent to
$\Lambda=U^{-1}\Z^2$ containing $\Gamma$. In
$V_q=q^{-1}\Gamma/\Gamma$ write $J=\Z^2/\Gamma$. The map
\[
 T:\F_q^2\longrightarrow V_q,\qquad t\longmapsto[Bt/q]
\]
is an isomorphism since $[\Gamma:B\Z^2]=|D|/q$ is prime to $q$,
and $T(\ker B)=J$. As $[x]\in J$ is nonzero and $T(\ell)\ne J$,
the $q-1$ choices of $t$ give distinct lines
$\langle[x]+Tt\rangle\ne J$. This is precisely the line of
$\Lambda$ required by integrality of $U(x+Bt/q)$. Thus there are
$\asymp q$ operations, with $O(1)$ per $t$. For the new pair
$B'=UB$, $x'=U(x+Bt/q)$ one has
\[
 B'\Z^2+q\Z^2=U\Gamma,\qquad
 \ker(B'\bmod q)=T^{-1}(\Lambda/\Gamma).
\]
The first identity follows by inclusion using $q\Lambda\subset\Gamma$
and equality of indices. The second follows by testing whether
$Bt'/q\in\Lambda$ for $t'\bmod q$. Hence $x'\notin\operatorname{im}B'$
modulo $q$ and $\ell\ne\ker(B'\bmod q)$, so the same degree bounds
apply at the output.

Call $\ell$ good if its inverse image $\Gamma(\ell)\subset\Z^2$
has shortest nonzero vector of length at least $q^{9/20}$.
There are $O(q^{9/10})$ bad lines by counting short vectors.
In a fixed enlarged box,
\begin{equation}\label{eq:fixedqbad}
 \mu(q\Vert D)\ll_N q^{-1},\qquad
 \mu(q\Vert D,\ \ker y\text{ bad modulo }q)\ll_N q^{-11/10}.
\end{equation}
Indeed we may relax $q\Vert D$ to $q\mid D$ on the fibre.
Modulo $q$ there are $O(q^3)$ rank-one blocks $B$, at most $q^2$
choices of $x$, and $q$ choices of $c$. The equation in $y$ is
a nonzero linear form equal to a nonzero constant, hence has $q$
solutions and at most one for each kernel line. The bounds follow
from Proposition~\ref{prop:count}.

\paragraph{Reversal.}
For either operation at $r=p$ or $q$ let $d_r(A)$ count its
choices, including multiplicities. On its domain put
\[
 K_r G(A)=\sum_{\theta}\frac{G(\theta A)}{d_r(\theta A)}
\]
and set this to zero elsewhere. The degree bounds give
$\|K_rG\|_\infty\ll\|G\|_\infty$. For a subset $\mathcal E$
of the domain invariant under the operation and an invariant
factor $F$, reindexing by the inverse choices gives
\begin{equation}\label{eq:fixedreverse}
 \int_{\mathcal E} FG\,d\mu=\int_{\mathcal E} FK_r G\,d\mu
\end{equation}
whenever $FG$ has bounded support. All operations and their
inverses enlarge a box by at most a fixed factor.

\subsection{A smooth average of linear forms}\label{sec:fixedsmooth}

Fix a nonnegative smooth compactly supported function $\psi$ on
$\R$, and put $\Psi(R/X)=\prod_{i,j}\psi(R_{ij}/X)$ for the six
entries of $R$. The height of a rational number is the maximum of
the absolute numerator and denominator in lowest terms.

\begin{lemma}\label{lem:fixedsmooth}
Let $L_1,\ldots,L_k$ be a bounded number of rational linear forms
on $\Q^{2\times3}$ of coefficient heights $M^{O(1)}$. Suppose
there exist three rational directions $w_1,w_2,w_3$ of heights
$M^{O(1)}$ such that $L_1(w_j)\ne0$ for all $j$, and each $L_i$,
$i>1$, vanishes on at least one direction. For $1$-bounded
functions $g_i$ supported in $[X]$, with
$\|g_1\|_{U^3(\Z/(4X)\Z)}\le e^{-Y}$, and a $1$-bounded
coefficient $a_0(R)$ periodic modulo $m\le M^{O(1)}$, one has
\[
 \left|X^{-6}\sum_{R\in\Z^{2\times3}}\Psi(R/X)a_0(R)
                      \prod_i g_i(L_i(R))\right|
       \ll M^{O(1)} e^{-Y}.
\]
The constants may depend on $\psi,k$ and the fixed height and
modulus exponents.
\end{lemma}

\begin{proof}
Clear denominators separately, replacing $L_i$ by $b_iL_i$
and $g_i$ by $G_i(n)=g_i(n/b_i)$, with $1\le b_i\le M^{O(1)}$.
Clear the directions as well. Take a prime $P$ between $M^{B_0}X$
and $2M^{B_0}X$ for a sufficiently large fixed $B_0$. On the
support of $\Psi$ all cleared forms take values in the centred
representatives of $\Z/P\Z$, as do all the rescaled supports.
The three nonzero distinguished evaluations stay nonzero modulo $P$.
Regarding $G_i$ as functions on this group, we have
\[
 \|G_1\|_{U^3(\Z/P\Z)}
   =(4X/P)^{4/8}\|g_1\|_{U^3(\Z/(4X)\Z)} .
\]
Indeed dilation by $b_1$ is invertible modulo $P$. A cube supported
in $[X]$ at either modulus lifts uniquely to an integral cube,
since the parallelogram identities on every face lift to equalities.
Only the normalizing count of four independent variables changes.

The normalized Fourier coefficients of $\Psi(R/X)a_0(R)$ on
$(\Z/P\Z)^6$, using centred representatives, have $\ell^1$ norm
$O_\psi(m^6)$. Expand $a_0$ into at most $m^6$ characters on its
own modulus. Each one-dimensional factor then has Fourier
coefficients bounded, uniformly in its modulation $\alpha$, by
\[
 \left|\frac1P\sum_{n\in\Z}\psi(n/X)e^{2\pi i n(\alpha-j/P)}\right|
 \ll_\psi \frac XP\big(1+X\|\alpha-j/P\|_{\R/\Z}\big)^{-2}.
\]
This follows by two finite differences and the trivial bound.
The sum over $j\bmod P$ is $O_\psi(1)$. In particular there is
no loss involving $\log X$ when $Y$ grows arbitrarily slowly.

For each resulting character average the cyclic summand over the
translations $R\mapsto R+\sum_{j=1}^3t_jw_j$ with independent
uniform $t_j\bmod P$, using the cleared directions. At fixed $R$
all factors other than $G_1$ can be grouped into three
$1$-bounded functions, the $j$th independent of $t_j$.
The character splits into one-variable factors and a constant,
so is included in this grouping. Apply Cauchy--Schwarz three
times, at step $j$ removing the factor independent of $t_j$ and
introducing two copies of $t_j$. The eighth power is bounded
by the average of the eight alternating conjugates of $G_1$
at the resulting cube. Its base point and three differences
are independent and uniform, since each distinguished multiplier
is nonzero modulo $P$. Thus the bound for the inner average
is $\|G_1\|_{U^3(\Z/P\Z)}$. Multiplying by the Fourier bound
and $(P/X)^6$ proves the claim.
\end{proof}

\subsection{Eliminating the top row}

\begin{proof}[Proof of Proposition~\ref{prop:retained}]
Let $F=f_{13}(c)$ and let $G$ be the product of the other eight
weights. Write $\mathcal E$ for $|D|\ge hX^2$ together with the
existence of $q\in\mathcal Q$ exactly dividing $D$. Let $J_p$ be
the indicator that $p$ is the first member of $\mathcal P$ dividing
$\Delta$, tested before the nonvanishing conditions on $x,y$.
Both $\mathcal E$ and $J_p$ are invariant under
\eqref{eq:fixedblock}. By \eqref{eq:fixedreverse} the sum inside
the absolute value in \eqref{eq:fixedretained} equals
\[
 S=\sum_{p\in\mathcal P}\int_{\mathcal E\cap\mathcal C_p}
                      J_p F K_pG\,d\mu .
\]
All nonzero contributions lie in a fixed enlarged box. Apply
Cauchy--Schwarz in $(p,A)$ there, putting $J_pF$ in the first
factor. The selectors are disjoint, so this factor costs $O_N(1)$.
For a smooth compactly supported $0\le W\le1$ equal to one on
$[0,1]$, we get
\begin{equation}\label{eq:fixedfirst}
 |S|^2\ll_N\sum_{p\in\mathcal P}
  \int_{\mathcal E\cap\mathcal C_p} W(c/X)|K_pG|^2\,d\mu .
\end{equation}
Here one can insert $W^{1/2}$ next to $K_pG$ before the inequality.
The support of $W$ and the bounded inverse operations keep the
right side in a fixed enlarged box.

Discard the unseparated centres, and in expanding the square discard
pairs on the same line. The latter number $O(p)$ at each centre,
each with degree weight $O(p^{-2})$. By \eqref{eq:fixedpbad}
the combined cost in \eqref{eq:fixedfirst} is
\[
 \ll_N\sum_{p\in\mathcal P}p^{-2}\ll_N \exp(-Y^a).
\]
Fix two remaining formal choices $(U_i,V_i)$, $i=1,2$.
There are $O(p^{16})$ pairs by counting the entries of the four
matrices of denominator $p$. Write $u_{ir}$ for row $r$ of $U_i$
and $b_{ij}$ for column $j$ of $V_i$ with a zero appended,
$j=1,2$. Put $b_{i3}=e_3=(0,0,1)^{\mathsf T}$. Write
$f^{(1)}=f$ and $f^{(2)}=\overline f$. The term for this pair is
\begin{align}
 I&=\int_{\mathcal E} F_0(z)G_0(A)\,d\mu,\qquad
 F_0(z)=\prod_{i,j=1}^2 f_{1j}^{(i)}(z b_{ij}),\label{eq:fixedpair}\\
 G_0(A)&=a_1(A)W(c/X)
 \prod_{\substack{1\le i,r\le2\\1\le j\le3}}
         f_{r+1,j}^{(i)}(u_{ir}Rb_{ij}).\nonumber
\end{align}
The four rows $u_{ir}$ are pairwise nonproportional for every
pair which contributes. The bounded coefficient $a_1$ contains
the membership test for $\mathcal C_p$, the separation and
distinct-line tests, both validity tests and the two reciprocal
output degrees. It is periodic of modulus $m=p^{O(1)}$. Indeed
one may enumerate the formal choices and test integrality and
congruences modulo $p$ after up to two successive operations,
with denominators dividing $p^4$. The line test compares the
lattices attached to the choices, and separation uses $x\bmod p$.
These tests define a periodic coefficient on all integral matrices,
without testing the determinant equality. We show uniformly that
\begin{equation}\label{eq:fixedtarget}
 |I|\ll_{C,N}p^{-24}.
\end{equation}

The factor $F_0$ depends only on $y$ and is invariant under
\eqref{eq:fixedshear}. Partition $\mathcal E$ by the largest
$q\in\mathcal Q$ with $q\Vert D$, an invariant selector for the
second operation. Apply \eqref{eq:fixedreverse} at this $q$ and
Cauchy--Schwarz as before, putting the entire selector and $F_0$
in the first factor. Since the inverse operations are bounded,
the supports of $F_0$ and $K_qG_0$ together lie in a fixed box.
For an absolute $C_1$ we obtain
\begin{equation}\label{eq:fixedsecond}
 |I|^2\ll_N \sum_{q\in\mathcal Q}
 \int_{\substack{|A_{ij}|\le C_1X,\ |D|\ge hX^2\\ R\in\mathcal D_q}}
                  |K_qG_0|^2\,d\mu .
\end{equation}
The first operation's restrictions now occur inside $G_0$, so
they need not be invariant under the second operation.

By \eqref{eq:fixedqbad} the part with bad $\ell$ is
$O_N(\sum_q q^{-11/10})$. On the remaining centres record
\[
 \beta=(\ell,z\bmod m,\xi),\qquad
 \ell=\ker(y\bmod q),\qquad |\xi-z/X|\le \tau,\qquad \tau=p^{-100},
\]
where $\xi$ runs through a fixed $\tau$-net of the bounded
top-row box of cardinality $O(\tau^{-3})$. There are
$O(qp^{O(1)})$ records, using only good lines. For each record
define $H_{q,\beta}(R)$ by the formula for $K_qG_0$, replacing
$W((zh_t)_3/X)$ by $W((\xi h_t)_3)$ and using the recorded
residue of $z$ in $a_1$. Set it to zero unless $R\in\mathcal D_q$
and $\ell\ne\ker(B\bmod q)$. The error at the actual record is
$O(\tau)$ by the Lipschitz bound and bounded degrees. Here
$q\nmid m$ determines $zh_t\bmod m$ from $z\bmod m$, and the
second operation's choices and degrees use only $R$ and $\ell$,
as proved above. In particular this prescription makes sense
even for records not realized by a top row over $R$.

Each $H_{q,\beta}$ is bounded and is a sum over a fixed list
of formal choices of terms
\begin{equation}\label{eq:fixedsummand}
 \frac1q a_{U,t,\beta}(R)
 \prod_{\substack{1\le i,r\le2\\1\le j\le3}}
 f_{r+1,j}^{(i)}(u_{ir}URh_tb_{ij}) .
\end{equation}
The coefficients are bounded, vanish for unavailable choices
and are periodic modulo $mq^{O(1)}$. As before, checking up to
two operations uses denominators dividing $q^4$, and testing
$q\Vert D$ uses $q^2$. Each $R,\beta$ has $O(q)$ active
choices, with $O(1)$ per $t$.

\medskip
\noindent\emph{Projection and the fourth moment.}
Choose $\psi$ in Lemma~\ref{lem:fixedsmooth} to majorize
$1_{[-C_1,C_1]}$ and write
\[
 \mathcal A(H)=X^{-6}\sum_{R\in\Z^{2\times3}}\Psi(R/X)H(R).
\]
For each $R$ with $|D|\ge hX^2$ there are $O_N(h^{-1})$ top
rows in the box completing it to determinant $N$. Bound the
integrand of \eqref{eq:fixedsecond} on good lines by
$2\max_\beta|H_{q,\beta}(R)|^2+O(\tau^2)$ and use this completion
bound on the first term. Positivity now lets us remove the
cutoff on $D$ and insert the smooth box majorant \emph{before}
expanding any further powers. Thus
\begin{align}
 |I|^2&\ll_N \sum_{q\in\mathcal Q} q^{-11/10}
                 +\tau^2\log Y+h^{-1}Z,\label{eq:fixedprojection}\\
 Z&=\sum_{q\in\mathcal Q}\mathcal A
                (1_{\mathcal D_q}\max_\beta|H_{q,\beta}|^2).\nonumber
\end{align}
We used \eqref{eq:fixedqbad} and $\sum_{q\in\mathcal Q}1/q\ll\log Y$
for the mesh error. Since $\mathcal A(1_{\mathcal D_q})\ll1/q$
by counting singular $B$ modulo $q$ in a box of radius $O(X)$,
another Cauchy--Schwarz inequality gives
\begin{equation}\label{eq:fixedfourth}
 Z^2\ll (\log Y)\sum_{q\in\mathcal Q}\sum_\beta
            \mathcal A(1_{\mathcal D_q}|H_{q,\beta}|^4).
\end{equation}

Expand the fourth power using \eqref{eq:fixedsummand}. For fixed
$R,\beta$ there are $O(q^2)$ active quadruples in which no $t$
occurs exactly once. Also discard quadruples of four distinct
$t$ collinear over $\Q$. Their number is $O(q^{11/4})$.
Indeed $\Gamma(\ell)$ has covolume $q$ and shortest length at
least $q^{9/20}$. Reducing a basis as above gives two vectors of
length $O(q^{11/20})$. By the inverse matrix formula each
representative $t$, of length $O(q)$, has integer coordinates
in this basis bounded by $n=O(q^{11/20})$. In this square choose
a first point in $O(n^2)$ ways. For a primitive direction of
maximum coordinate magnitude $s$, there are $O((n/s)^3)$ choices
of the three nonzero integral steps. Summing over $O(s)$ directions
at each $s\ll n$ gives $O(n^5)$ possibilities. Each $t$ permits
$O(1)$ active choices. With the factor $q^{-4}$, the number of
records and the mass $O(1/q)$ of $\mathcal D_q$, the discarded
part of the right side of \eqref{eq:fixedfourth} is at most
\begin{equation}\label{eq:fixeddiscard}
 \ll p^{O(1)}(\log Y)\sum_{q\in\mathcal Q} q^{-5/4}.
\end{equation}

In a remaining quadruple choose a $t_*$ occurring exactly once
and let $U_*$ be its matrix. Use the distinguished form
\[
 u_{11}U_*R v_*,\qquad v_*=h_{t_*}e_3,
\]
weighted by $f_{23}$ or its conjugate. Exactly four pairwise
nonproportional rows $u_{ir}U_*$ occur at this column. All other
columns lie in at most three rational subspaces missing $v_*$.
Indeed the columns $h_tb_{ij}$ for $j\le2$ lie in the plane
of zero third coordinate. The other columns $(t/q,1)^{\mathsf T}$
with $t\ne t_*$ have at most three distinct values. If there
are at most two, take their lines. If there are three, some
pair spans a plane missing $v_*$, since otherwise all four
points in the chart of third coordinate one would be collinear.
Take that plane and the line of the remaining point.

For $k=1,2,3$ take a rank-one direction $w_k=a_k b'_k$,
where $a_k$ is a two-component column annihilated by the $k$th
of the three other rows at $v_*$, and the three-component row
$b'_k$ annihilates the $k$th of the subspaces just constructed,
omitting this last constraint for unused slots. Choose
$u_{11}U_*a_k\ne0$ and $b'_kv_*\ne0$, possible by the separation
and subspace properties. Solving these fixed-size systems by
minors gives height $M^{O(1)}$. Thus every competing form
vanishes on at least one $w_k$, and the distinguished form
vanishes on none.

All form heights and coefficient periods, including the indicator
of $\mathcal D_q$, are $M^{O(1)}$. The total number of formal
quadruples, records and primes is also $M^{O(1)}$, by the bounds
on $qU$ and $t$. Lemma~\ref{lem:fixedsmooth} therefore bounds
the remaining part of \eqref{eq:fixedfourth} by $M^{O(1)}e^{-Y}$.
For every fixed $A_0>0$ this and \eqref{eq:fixeddiscard} are
$O_{A_0}(p^{-A_0})$, since $b<u$ and $v<1$. The same holds for
$\sum_{q\in\mathcal Q}q^{-11/10}$. As $h^{-1}\le Y^C$ and
$\tau=p^{-100}$, \eqref{eq:fixedprojection} gives
\eqref{eq:fixedtarget}.

Finally \eqref{eq:fixedfirst} and the count of formal first
pairs give
\[
 |S|^2\ll_{C,N} \exp(-Y^a)+
     \sum_{p\in\mathcal P}p^{16-24}\ll_{C,N}\exp(-Y^a).
\]
This proves \eqref{eq:fixedretained}, with room in the exponent.
\end{proof}

\section{The discarded matrices and the prime count}\label{sec:sieve}
We first give the sieve estimates which allow us to use
Proposition~\ref{prop:retained}. Keep its notation $\mathcal P$,
$\mathcal Q$, $a,b,u,v$ and $\mathcal G$. Write $L=\log X$.

\subsection{An upper sieve on the determinant level}
At each prime $p\le z$, let $\Omega_p$ be a forbidden event
depending on $A\bmod p^2$, possibly empty, and put
$\omega(p)=\nu_{N,p^2}(\Omega_p)$. We use events with $\omega(p)<1$
and $\omega(p)\le 10/p+O(p^{-2})$ for $p$ sufficiently large. For
the finitely many smaller primes we allow a fixed bound away from
one depending on $N$. The product condition of the fundamental lemma
of sieve theory, with dimension ten, follows from Mertens' formula,
\[
 \prod_{w<p\le t}(1-\omega(p))^{-1}
  \le (1+O_N(1/\log w))(\log t/\log w)^{10}
   \qquad(2\le w\le t).
\]
For squarefree $d$ the normalized mass in the positive cube where
$\Omega_p$ holds for all $p\mid d$ is
\[
 I_0 C_N\prod_{p\mid d}\omega(p)+O_N(d^{16}X^{-\eta})
\]
by Proposition~\ref{prop:count} and independence at distinct primes.
Choose a fixed $\delta>0$ with $18\delta<\eta$.
Summing the errors for $d\le X^\delta$ gives $O_N(X^{-\delta})$.

The fundamental lemma in fixed dimension \cite[Chapter 6]{IK},
with sieve level $X^\delta$ and $s=\delta L/\log z$ sufficiently
large, now gives for the normalized mass avoiding all the forbidden
events
\begin{equation}\label{eq:fund}
 I_0 C_N \prod_{p\le z}(1-\omega(p))
     \big(1+O_N(e^{-c_0s})\big)+O_N(X^{-\delta})
\end{equation}
with some $c_0>0$. One applies the upper and lower sieve weights
to the squarefree integer formed by multiplying the primes at
which a matrix lies in the forbidden set. We will need only the
upper bound by a constant times the product, plus the additive
error, when $z$ is a small fixed power of $X$.

The relevant prime sums are
\begin{equation}\label{eq:mertens}
 \sum_{p\in\mathcal P}\frac1p=(b-a)\log Y+O(1),
 \qquad \sum_{q\in\mathcal Q}\frac1q=(v-u)\log Y+O(1).
\end{equation}
Indeed $\log\log\exp(Y^b)=b\log Y$.
Since $b-a=v-u=1/4$, avoiding all events $p\mid\Delta$ in the
first range or all $q\Vert D$ in the second costs $O_N(Y^{-1/4})$
by \eqref{eq:sieveaux} and \eqref{eq:fund}, used separately with
$z=M=\exp(Y^v)$. Here $s\to\infty$ uniformly for $Y\le L$.

\begin{proof}[Proof of Theorem~\ref{thm:u3}]
By even permutations of rows and columns we can take the specified
entry to be $(2,3)$. Put $h=Y^{-4}$. Failure of the minor cutoff
costs $O_N(Y^{-2}+X^{-\eta})$ by \eqref{eq:fixedminor}. Failure
of a nonzero-vector test at the selected prime costs at most
\[
 O_N\left(\sum_{p\in\mathcal P}p^{-2}
                 +M^{17}X^{-\eta}\right)
\]
by \eqref{eq:sievezero} and \eqref{eq:fixedcount}. The two other
omissions were bounded above. The contribution on $\mathcal G$
is estimated by Proposition~\ref{prop:retained}. This proves the
result for sufficiently large $Y$, and bounded $Y$ follows by
\eqref{eq:unweighted}.
\end{proof}

\subsection{Sieving with the weights in place}
Assume now that $4\mid N$. Put
\[
 Q=\exp((2L)^{1/10}),\qquad
 W_Q=\prod_{p\le Q}p,\qquad
 \mathcal C_Q(a)=\frac{W_Q}{\varphi(W_Q)}1_{(a,W_Q)=1}.
\]
Choose $\xi>0$ sufficiently small for \eqref{eq:fund} at
$z=X^\xi$, with $\xi<1/2$, and put
$\lambda(a)=(\log a)1_{a\ \mathrm{prime},\ a>z}$.
Throughout this subsection take $Y=L^\kappa$ for a sufficiently
small fixed $0<\kappa<1/10$. Thus both auxiliary prime ranges lie
below $Q$, and $Q<z$ for $X$ large.

For any set $J$ of $j$ entries give them weight $\lambda$ and
the other entries weight $\mathcal C_Q$. The product is nonnegative
and at most a constant times $L^j(\log Q)^{9-j}$ on the set
where the $J$ entries avoid all prime divisors up to $z$ and the
others avoid all up to $Q$. It vanishes off this set. For these
roughness requirements the product in \eqref{eq:fund} is
\begin{equation}\label{eq:roughproduct}
        \asymp_N (\log z)^{-j}(\log Q)^{-(9-j)}.
\end{equation}
Indeed \eqref{eq:sieverough} applies away from the fixed prime
divisors of $N$, and at all fixed primes the all-unit event has
positive probability by \eqref{eq:betaid}.
This cancels the weight bound up to a constant.

To bound the weighted mass with no $p\mid\Delta$ in $\mathcal P$,
add that divisibility event to the forbidden set at each such
prime. The product in \eqref{eq:roughproduct} acquires the factor
\[
 \prod_{p\in\mathcal P}
       (1-\Pr_p(\{p\mid\Delta\}\,|\,\mathcal U_p))
       \ll Y^{-1/4}
\]
by the conditional estimate \eqref{eq:sieveaux} and
\eqref{eq:mertens}. The same holds for absence of $q\Vert D$ in
$\mathcal Q$. In both cases the combined forbidden probabilities
satisfy the sieve hypothesis above. The additive remainder in
\eqref{eq:fund} is harmless even multiplied by $O(L^9)$.
The nonzero-vector tests are automatic. Finally take $h=L^{-40}$
in Proposition~\ref{prop:retained}. By \eqref{eq:fixedminor} the
weighted loss from this cutoff is $O_N(L^{-11})$. Thus, uniformly
over these mixtures, the weighted normalized mass on the complement
of $\mathcal G$ is
\begin{equation}\label{eq:weightedloss}
                      O_N(Y^{-1/4}+L^{-11}).
\end{equation}

\subsection{Replacement and evaluation}
We use an estimate of Leng \cite{leng} (see also \cite[Proposition 1.3]{GP})
with their parameter $N$ set to $X^2$ for the von Mangoldt function and the Cram\'er model,
\[
       \|\Lambda-\mathcal C_Q\|_{U^3}
                    \ll \exp(-L^{\kappa_0})
\]
for an absolute $\kappa_0>0$, decreasing the exponent if needed
for the bounded change of normalization. We use this result
directly in its form without an exceptional character.
The difference $\Lambda-\lambda$ is bounded by $L$ and supported
on at most $O(z+X^{1/2}L)$ points. Retaining only the support
restriction at one vertex of the cube, we obtain
\[
 \|\Lambda-\lambda\|_{U^3}
      \ll L\left((z+X^{1/2}L)/X\right)^{1/8}.
\]
Take $\kappa<\min(\kappa_0,1/10)$. Telescope the nine replacements
of $\lambda$ by $\mathcal C_Q$, moving the difference in each term
to position $(2,3)$ by even permutations. After division of each
factor by $C_1 L$ with a fixed sufficiently large $C_1$, the
weights are $1$-bounded and the difference has $U^3$ norm at most
$e^{-Y}$. The retained set is chosen afresh for each permutation.
Its contribution after restoring the scale is
$O_N(L^9\exp(-Y^{1/8}/4))$ by Proposition~\ref{prop:retained}
with $C=40/\kappa$. On its complement, dominate the difference
in absolute value by $\lambda+\mathcal C_Q$ and use
\eqref{eq:weightedloss}. In the notation $T_N(g,\ldots,g)$ for
nine identical weights we conclude
\begin{equation}\label{eq:replaceprime}
 T_N(\lambda,\ldots,\lambda)=T_N(\mathcal C_Q,\ldots,\mathcal C_Q)
                         +O_N(L^{-\kappa/4}).
\end{equation}
It is important here that the power saving in Theorem~\ref{thm:u3}
on its own would be insufficient after multiplication by $L^9$.

Apply \eqref{eq:fund} with $z$ there replaced by $Q$ and all
nine entries required to be units at every $p\le Q$.
Now $s=2^{-1/10}\delta L^{9/10}$. Multiplying by
$(W_Q/\varphi(W_Q))^9$ gives, for every fixed $A_0>0$,
\begin{align*}
 T_N(\mathcal C_Q,\ldots,\mathcal C_Q)
   &= I_0 C_N\prod_{p\le Q}(1-p^{-1})^{-9}\nu_{N,p}(\mathcal U_p)
                                     +O_{N,A_0}(L^{-A_0})\\
   &= I_0\mathfrak S(N)+O_{N,A_0}(L^{-A_0}).
\end{align*}
The last equality follows from \eqref{eq:alpha} and
\eqref{eq:betaid}, as the two tails for $p>Q$ are $1+O_N(Q^{-1})$.

For prime matrices with some entry less than $X/L^{30}$,
\eqref{eq:fixedentry} gives the upper bound $O_N(X^6/L^{30})$
even without primality. Their contribution with logarithmic
weights divided by $X^6$ is $O_N(L^{-21})$. On the rest, all
entries exceed $z$ and each prime logarithm is $L+O(\log L)$.
This proves the asserted unweighted prime asymptotic. It also
gives the same normalized main term and a logarithmic saving
for $T_N(\Lambda,\ldots,\Lambda)$ by the one-entry bound on
proper prime powers and primes up to $z$.

\subsection{Boxes and congruences for the prime matrices}
\begin{corollary}\label{cor:primeweights}
Let $4\mid N$ and fix $m\ge1$. Write $\nu^\times_{N,m}$ for
$\nu_{N,m}$ conditioned on all nine entries being coprime to $m$.
For an axis-parallel box $\mathcal B\subset(0,1]^9$ and a
$1$-bounded function $a$ on residue matrices modulo $m$, we have
uniformly in the box and $a$
\[
 \frac{L^9}{X^6}
 \sum_{\substack{A_{ij}\in [X]\ \mathrm{prime},\ \det A=N\\
                 A/X\in\mathcal B}}a(A\bmod m)
 =\lambda_0(\mathcal B)\,\mathfrak S(N)
              \E_{\nu^\times_{N,m}}a+O_{N,m}(L^{-c}).
\]
In particular for continuous fixed weights $h_{ij}$ on
$[0,1]\times(\Z/m\Z)$, the sum with weights
$\prod_{ij}h_{ij}(A_{ij}/X,A_{ij}\bmod m)$ in the full cube
has normalized limit
\[
 \mathfrak S(N)\int_{(0,1]^9}\E_{A\sim\nu^\times_{N,m}}
             \prod_{ij}h_{ij}(B_{ij},A_{ij})\,d\lambda_0(B).
\]
\end{corollary}
\begin{proof}
Separate the finitely many residue matrices and fix one of them.
In \eqref{eq:replaceprime} each entry now has an additional
interval and residue indicator. They can be dropped for the
upper bounds on omissions. At the distinguished entry multiplication
by these indicators increases the $U^3$ norm by a factor at most $O_m(L)$.
Indeed the normalized Fourier coefficients of an interval intersected
with a residue class modulo $m$, viewed in $\Z/(4X)\Z$, have
$\ell^1$ norm $O_m(1+\log X)$ by the geometric sum bound. Use
the triangle inequality and invariance of the norm under modulation.
This still permits the same $Y=L^\kappa$. For the model evaluation
in \eqref{eq:fund}, impose the chosen residue and the unit conditions
at primes dividing $m$ in the original count and sieve the remaining
primes. The counting errors acquire only a factor $O_m(1)$ by
\eqref{eq:fixedcount}. The product of local unit probabilities
at $p\mid m$ is replaced by the probability of the chosen residue
with these unit conditions. The ratio is its mass under
$\nu^\times_{N,m}$, by independence. Removing logarithms as before
proves the first assertion. The second follows by uniform step
approximation and bounded total normalized prime mass.
\end{proof}

\section{Nilsequences and the rank-two orbit}\label{sec:marked}

For fixed $N\ne0$ we prove that each of nine structured weights may be
replaced by its mean on progressions and macroscopic intervals, all
nine replacements being made simultaneously. The real matrix in the
limit belongs to a homogeneous space with a nonreductive stabilizer.
Two unipotent subgroups of this stabilizer will be important in
identifying the possible obstructions to equidistribution.

A polynomial nilsequence here has the form $F_X(\Lambda p_X(n))$ on a fixed
compact nilmanifold $\Lambda\backslash U$, where $U$ is connected, simply
connected and nilpotent. The functions $F_X$ are uniformly bounded and
equicontinuous. The logarithm of $p_X$ is an ordinary Lie-algebra-valued polynomial
of bounded degree with unrestricted real coefficients. This includes polynomial
sequences for any fixed filtration by the polynomial Taylor expansion and
the Baker--Campbell--Hausdorff formula. Right cosets are equally admissible by
inverting the group elements. A finite list of possible nilmanifolds also suffices.
By composing the observable with radial projection to the closed unit disk,
we can take $|F_X|\le1$ everywhere when its values along the sequence are
$1$-bounded.

\begin{proposition}[Simultaneous replacement]\label{prop:nil}
Suppose all nine weights are $1$-bounded polynomial nilsequences as above. From any sequence
$X\to\infty$ we can pass to a subsequence on which there are a fixed positive
integer $m$ and continuous $1$-bounded functions
$h_{ij}:(\Z/m\Z)\times[0,1]\to\mathbb C$ such that, putting
$h_{ij,X}(n)=h_{ij}(n\bmod m,n/X)$, we have
\begin{align}
 \frac1X\sum_{\substack{1\le n\le tX\\ n\equiv r\ (q)}}
    (f_{ij}(n)-h_{ij,X}(n))&\longrightarrow0
       &&(0\le t\le 1,\ q,r\text{ fixed}),\label{eq:nilmeans}\\
 T_N(f)-T_N(h_X)&\longrightarrow0.\label{eq:nilreplace}
\end{align}
The first assertion is uniform in $t$ for each fixed $q$.
\end{proposition}

The proof puts the nine evaluations in one compact nilmanifold on which
left and right changes of integral basis act. The main step is to show that
in the limit this extra coordinate has Haar distribution, independently of
the real matrix and any fixed congruence conditions.

\subsection{Separating rational and slowly varying factors}\label{sec:factor}
We prove Proposition~\ref{prop:nil} in the next several steps. Take a direct product so that all nine functions are evaluated along the same
$p_X$ in the same group $U$. Use the rational structure on its Lie algebra
$\mathfrak u$ supplied by $\Lambda$. We use the standard facts of Mal'cev
theory that multiplication and changes between exponential and Mal'cev
coordinates are rational polynomials, that rational connected subgroups
inherit lattices, and that rational conjugates of a lattice are commensurable
with it. See \cite[Section 2 and Appendix A]{GreenTaoNil}.
For the commensurability assertion, conjugating an integral point by
a fixed rational element gives coordinates of bounded denominator.
Reduction by the lattice preserves a bounded-denominator property
by the polynomial group law. There are only finitely many such points
in a compact fundamental set. Apply this in both directions.

After passage to a subsequence we have a factorization
\begin{equation}\label{eq:factored}
 p_X(n)=r_X(n)\,b_X(n)\,s_X(n/X),\qquad
 \log b_X(n)=\sum_{k=1}^K n^k v_{k,X},\quad v_{k,X}\in E_k.
\end{equation}
Here $E_k\subset\mathfrak u$ are fixed rational subspaces, zero for $k>K$,
with $[E_i,E_j]\subset E_{i+j}$. Write
$B_k=\sum_{i+j=k,\ i,j\ge1}[E_i,E_j]$. The coefficients satisfy
\begin{equation}\label{eq:irr}
 X^k\|\ell(v_{k,X})\|_{\R/\Z}\longrightarrow\infty
 \quad\text{for every nonzero rational linear form }\ell:E_k\to\R
 \text{ vanishing on }B_k .
\end{equation}
The maps $s_X$ converge uniformly on $[0,1]$ to a continuous map $s$.
There are fixed rational elements $r_a$ for $a\in\Z/m\Z$ with
$\Lambda r_X(n)=\Lambda r_{n\bmod m}$ for every integer $n$.

Here is the factorization argument. By left multiplication by an element of
$\Lambda$, take $p_X(0)$ in a fixed compact set, then put it in the right
factor and start with $b_X(n)=p_X(n)p_X(0)^{-1}$. If the degree of its
logarithm is at most $D_0\ge1$, take $E_k$ initially to be term
$\lceil k/D_0\rceil$ of the lower central series of $\mathfrak u$, starting
at term one, with $K=D_0$ times the nilpotency class of $U$. If \eqref{eq:irr} fails, pass to a subsequence with
$\ell(v_{k,X})=a_X+\eta_X$ where $a_X\in\Z$ and
$\eta_X=O(X^{-k})$. Choose a fixed rational $w\in E_k$ with $\ell(w)=1$.
Replace $b_X(n)$ by
\[
   \exp(-a_X n^k w)\, b_X(n)\, \exp(-\eta_X n^k w)
\]
and absorb the inverse factors into the two outside factors of
\eqref{eq:factored}. In degree $k$ the new coefficient lies in
$E_k\cap\ker\ell$. Every other coefficient remains in its own subspace by
the bracket condition. Shrinking $E_k$ in this way preserves that condition
since $\ell(B_k)=0$. The sum of dimensions decreases, so this stops. All
slow factors have a uniformly convergent subsequence. The left factors have
logarithms with rational polynomial coefficients of bounded denominator,
although their numerators may grow. Consequently their products have only
finitely many possible cosets and a common period modulo $\Lambda$.
Indeed, in Mal'cev coordinates the product at $n+m$ times the inverse at $n$
is a rational polynomial in $n,m$ of bounded denominator with zero constant
term in $m$. Take $m$ divisible by all denominators. The same argument
compares two values at a fixed $n$ whose coordinate numerators agree modulo
a sufficiently divisible fixed integer. Pass to a subsequence to fix the
cosets on the period.

Put $U'=\exp(\sum_k E_k)$ and
$\Lambda'=U'\cap\bigcap_a r_a^{-1}\Lambda r_a$, a lattice in $U'$.
This choice ensures that $\Lambda r_a b$ is well defined for
$\Lambda' b\in\Lambda'\backslash U'$. Passing to uniform limits of the
observables, there are continuous functions $\Phi_{ij}$ such that uniformly
on $[X]$,
\begin{equation}\label{eq:phi}
 f_{ij}(n)=\Phi_{ij}(n\bmod m,n/X,\Lambda'b_X(n))+o(1).
\end{equation}
Indeed the map into the original nilmanifold is
$(a,t,\Lambda'b)\mapsto \Lambda r_a b s(t)$.

For a single integer variable, $\Lambda'b_X(n)$ becomes Haar distributed
on each fixed residue class in each interval of length comparable with $X$
inside $[X]$. To see this, apply the one-parameter quantitative Leibman
theorem \cite[Theorem 2.9]{GreenTaoNil}, using inversion for the
left-lattice convention. A failure gives, on a subsequence,
a fixed nontrivial horizontal character of $U'$ whose composition with the
sequence on that progression has bounded $C^\infty$ norm at scale $X$.
Here polynomiality for a fixed filtration follows by stretching the lower
central series as above, or by \cite[Section 6]{GreenTaoNil}. The differential of
the character is rational and annihilates $[\mathfrak u',\mathfrak u']$.
Take the largest $k$ on which its restriction $\ell$ to $E_k$ is nonzero.
In the binomial basis on a progression of step $q$, its top coefficient
is $k!q^k\ell(v_{k,X})$, contradicting \eqref{eq:irr}. The restriction to
the trivial group causes no difficulty. Thus \eqref{eq:nilmeans} holds with
\begin{equation}\label{eq:nilmeanform}
 h_{ij}(a,t)=\int_{\Lambda'\backslash U'}\Phi_{ij}(a,t,z)\,dz
\end{equation}
using Haar probability. One subdivides into intervals and separates residues
modulo $\mathrm{lcm}(q,m)$. Uniformity in $t$ follows by a finite mesh.

\subsection{The nilpotent group carrying the evaluations}\label{sec:mark}
Write $G=\SL_3(\R)$ and $\Gamma=\SL_3(\Z)$. For column variables $u,v\in\R^3$ let $W_k$ be the real space of
bihomogeneous polynomials of bidegree $(k,k)$ in $(u,v)$.
The group $L=G\times G$ acts on these polynomials and on matrices by
\[
 ((g_1,g_2)F)(u,v)=F(g_1^{\mathsf T}u,g_2^{-1}v),\qquad
 (g_1,g_2)A=g_1 A g_2^{-1}.
\]
Let $P$ be the simply connected nilpotent group with Lie algebra
\[
 \mathfrak p=\bigoplus_{k=1}^{K} W_k\otimes E_k
\]
and pointwise bracket. It is a group of maps into $U'$, with pointwise
multiplication. Its lattice $\Pi$ consists of those maps taking all integral
pairs $(u,v)$ to $\Lambda'$. To see that this is a lattice, use
Mal'cev coordinates for $U'$ adapted to $\Lambda'$. The coordinates of
each map are polynomials in $(u,v)$ of degree bounded by a fixed $D_*\ge K$.
They are integer-valued on $\Z^6$ if and only if they are integer-valued on
$R_*=\{0,\ldots,D_*\}^6$, by expansion in the multivariate binomial
basis using finite differences at zero. Evaluation on $R_*$ embeds $P$
as a connected rational subgroup of $(U')^{R_*}$. Indeed its Lie algebra
is the image of an injective rational linear map by polynomial interpolation.
Thus $\Pi$ corresponds to the intersection with $(\Lambda')^{R_*}$,
a lattice inducing the indicated rational structure by Mal'cev theory.
It is preserved by $\Gamma^2$.

For each integral $A$ define
\begin{equation}\label{eq:themark}
 z_A=\Pi F_A,\qquad F_A(u,v)=b_X(u^{\mathsf T}A v).
\end{equation}
Then $F_A\in P$ and the assignment is equivariant for $\Gamma^2$.
Evaluation at all nine pairs $(e_i,e_j)$ is a surjective homomorphism
$P\to(U')^9$, since the monomials $u_i^k v_j^k$ allow independent
prescription of the nine logarithms in $\sum_k E_k$. Thus the map on
lattice quotients takes Haar probability to the product of nine Haar
probabilities. Also $W_i W_j$ spans $W_{i+j}$ by factoring monomials.
The abelianization and its horizontal lattice are therefore
\begin{equation}\label{eq:abmark}
 V=\mathfrak p/[\mathfrak p,\mathfrak p]
   =\bigoplus_k W_k\otimes(E_k/B_k),\qquad
 D=\text{image of }\Pi\text{ in }V .
\end{equation}
Here $D$ is a full rational lattice. We write $\bar z$ for the projection
of $z\in\Pi\backslash P$ to $V/D$.

\subsection{Lifting the marked limit}\label{sec:lift}

Let $D_0=\operatorname{diag}(1,1,0)$ and
$\mathcal O=\{B\in\Mat_3(\R):\operatorname{rank}B=2\}$.
The action of $L$ identifies $\mathcal O$ with $L/H$, where
\[
 H=\left\{\left(
   \begin{pmatrix}C&a\\0&(\det C)^{-1}\end{pmatrix},
   \begin{pmatrix}C&0\\b^{\mathsf T}&(\det C)^{-1}\end{pmatrix}
             \right): C\in\GL_2(\R),\ a,b\in\R^2\right\}.
\]
Indeed $g_1D_0=D_0g_2$ gives the displayed stabilizer. Transitivity
follows by choosing bases of the source and target, adjusting their
determinants using the kernel and a complement of the image. The
two vector groups in the radical have reciprocal determinants under
conjugation by the common Levi factor, so $H$ is unimodular. On
$\mathcal O$ the coarea measure $\lambda_0$ is $L$-invariant, since
$L$ preserves both Lebesgue measure on matrices and the determinant.
We normalize the Haar measures on $L,H$ compatibly with
$\lambda_0$ on $L/H$.

For a fixed residue matrix $A_0\bmod m$, write
$\Gamma_m=\ker(\Gamma\to\SL_3(\Z/m\Z))$. Pass to a vague limit
on $\Mat_3(\R)\times(\Pi\backslash P)$,
\begin{equation}\label{eq:mulimit}
 \mu=\lim_{X\to\infty}X^{-6}
     \sum_{\substack{A\in\Mat_3(\Z),\ \det A=N\\ A\equiv A_0\ (m)}}
            \delta_{(A/X,z_A)} .
\end{equation}
Proposition~\ref{prop:count} gives locally bounded mass and identifies
the projection onto the matrix coordinate as $c\lambda_0$, where
$c=C_N\nu_{N,m}(A_0)$. Here we pass from boxes to compactly supported
continuous functions by approximation. The measure $\lambda_0$ gives
full mass to $\mathcal O$. Thus we may regard $\mu$ as a measure on
$\mathcal O\times(\Pi\backslash P)$. It is invariant under
$\Gamma_m^2$, by equivariance of \eqref{eq:themark} and the use of
the full, untruncated determinant level in \eqref{eq:mulimit}.
Our aim is to prove
\begin{equation}\label{eq:muhaar}
              d\mu(B,z)=c\,d\lambda_0(B)\,dz ,
\end{equation}
where $dz$ is Haar probability on $\Pi\backslash P$.
We may take $c>0$.

Use the semidirect product $J=L\ltimes P$, with multiplication
$(l,p)(l',p')=(ll',p(l p'))$, and its lattice
$\Omega=\Gamma_m^2\ltimes\Pi$. The $L$-action on $P$ preserves Haar
measure since $L$ has no nontrivial positive real characters. For
$F\in C_c(J)$ set
\[
 \widehat\mu(F)=
 \int_{\mathcal O\times(\Pi\backslash P)}
   \int_H\sum_{\gamma\in\Pi}
        F(l_B h,\gamma p)\,dh\,d\mu(B,\Pi p),
 \qquad l_B D_0=B,
\]
where $l_BD_0$ denotes the action of $L$ on matrices.
The inner integral is independent of the choices of $l_B,p$.
Local sections show that it is continuous with compact support on
the base. The lift is left $\Omega$-invariant and right
$H$-invariant, viewing $H$ as the subgroup $(H,1)$ of $J$. It
descends to a finite measure on $\Omega\backslash J$. Indeed its
projection to $\Gamma_m^2\backslash L$ is $c$ times Haar measure,
by the quotient integral formula applied to the matrix marginal
$c\lambda_0$. Equivalently, over a fundamental set for
$\Gamma_m^2\backslash L$ one counts exactly one representative
of each $\Pi$-coset in the fibre. Since $\Gamma_m^2$ has finite
covolume, this also proves finiteness. The lift is injective, by
restricting in local trivializations to one representative of
each $\Pi$-coset and a set of finite positive $H$-volume. The
measure on the right of \eqref{eq:muhaar} lifts to Haar measure
up to a scalar.

\subsection{The projection of the ergodic components}

Let $S$ be the subgroup of $H$ in which $C\in\SL_2(\R)$.
It is connected and generated by one-parameter groups acting
by unipotent adjoint transformations on $J$, by the algebraic
actions on the spaces $W_k$. The Haar probability on
$\Gamma_m^2\backslash L$ is ergodic for the right action of $S$.
Indeed the paired diagonal elements $(a_t,a_t)$ with
$a_t=\operatorname{diag}(e^t,e^{-t},1)$ belong to $S$.
Each elementary unipotent in either factor separately is contracted
under conjugation by these elements in one time direction.
Consequently an $S$-fixed $L^2$ vector is fixed by each such
unipotent. To see this, conjugate the unipotent by $(a_t,a_t)$
in the contracting direction and use strong continuity of the
right regular representation and invariance of the vector. As
the elementary unipotents generate $L$, the vector is constant.

Normalize the descended lift to a probability and take its
$S$-ergodic decomposition. Almost every component projects to Haar
probability on $\Gamma_m^2\backslash L$ by the preceding ergodicity
and extremality. Ratner's measure classification, in the form
\cite[Theorem 1.1]{ShahRatner} applied after inversion, makes
each such component homogeneous on a closed orbit $\Omega h M$,
where $M$ is a closed subgroup of $J$ containing $S$ and
$hMh^{-1}\cap\Omega$ is a lattice in $hMh^{-1}$. We may take $M$
connected. Indeed its identity component contains $S$, and the
identity-component orbits are open in that homogeneous space,
so ergodicity gives a single such orbit. We claim that $M$
projects onto $L$. If the differential of this projection did
not have full rank, the projected orbit would be a countable
union of images of lower-dimensional smooth charts and hence
Haar null. Surjectivity of the differential implies surjectivity
of the group map, as $L$ is connected.

\subsection{Excluding the rational graphs}\label{sec:proper}

We first establish a null-set assertion for $\mu$. For $k\ge1$
and a nonzero rational functional $\ell$ on $E_k/B_k$, multiply
$\ell$ by a positive integer so that the coefficients of the
image of $D$ under the map
$\pi=1\otimes\ell:V\to W_k$ (zero on the other summands) are
integral in the monomial basis. Let $Z_j(z)$ be the coefficient
of $u_1^k v_j^k$ in $\pi\bar z$ modulo one. At the original
marks this is $\ell(v_{k,X})A_{1j}^k\bmod 1$.
The image of $\mu$, restricted to any compact set, under
\[
             (B,z)\longmapsto(B_{11},B_{12},Z_1(z),Z_2(z))
\]
is absolutely continuous with respect to Lebesgue measure times
Haar measure on $\T^2$.

To prove this, insert a continuous compactly supported cutoff
between zero and one, supported where the first two rows of $B$
have cross product of norm greater than $\epsilon>0$. For each
pair of integral rows in the corresponding scaled box there are
$O_{N,\epsilon}(1)$ possible third rows, by the row-pair bound.
The image measure is therefore dominated in the limit by a
constant times the limit of the following unrestricted measures,
for some fixed $C_1$,
\[
 X^{-2}\sum_{|a|,|b|\le C_1 X}
 \delta_{(a/X,b/X,\,\ell(v_{k,X})a^k\bmod 1,\,
                           \ell(v_{k,X})b^k\bmod 1)} .
\]
These converge to Lebesgue measure on $[-C_1,C_1]^2$ times Haar
probability on $\T^2$. This follows separately in the two
variables from Weyl's criterion and \eqref{eq:irr}. More explicitly,
failure of cancellation for a nonzero Fourier mode on a fixed
scaled interval, by the inverse Weyl estimate
\cite[Proposition 4.3]{GreenTaoNil}, would give a fixed nonzero
integer multiple of $\ell(v_{k,X})$ at distance $O(X^{-k})$
from an integer on a subsequence. This contradicts \eqref{eq:irr}.
The first two rows are independent $\lambda_0$-almost everywhere:
the contrary condition is a proper algebraic condition on the
connected smooth rank-two orbit. Exhausting by the indicated
cutoffs proves the assertion.

Consequently the following set is $\mu$-null,
\begin{equation}\label{eq:badgraph}
 \left\{(B,z): (Z_1(z),Z_2(z))\in
  \Q^2+c'(B_{11}^k,B_{12}^k)\pmod1
                     \text{ for some }c'\in\R\right\}.
\end{equation}
For each pair of real entries the allowed pair of phases lies on
a countable union of images of compact line segments in $\T^2$.
The null-set assertion holds for the lift locally and also for
the countable union of the lattice translates of the lifted set.

Return to a component on $\Omega h M$ which projects onto the
whole base, and let $\mathfrak w$ be the image of
$\operatorname{Lie}(M)\cap\mathfrak p$ in $V$. It is $L$-invariant
because inner automorphisms of $P$ act trivially on $V$.
The projection of $hMh^{-1}\cap\Omega$ is discrete in $L$,
being contained in $\Gamma_m^2$. It is a lattice in $L$ and
its kernel is a lattice in $hMh^{-1}\cap P$, by disintegration
of the finite homogeneous measure over the projected quotient.
In particular the projection has finite index in $\Gamma_m^2$.
The kernel group $M\cap P$ is connected. Indeed the homotopy
sequence of $M\to L$ shows that it has only finitely many
components, since $M$ is connected and $\pi_1(L)$ is finite.
In a simply connected nilpotent group such a subgroup is connected:
some positive power of each element lies in the identity component,
which also contains its unique root of that order.
Thus $hMh^{-1}\cap P$ is a connected subgroup with a lattice
in $\Pi$, so its Lie algebra is rational. Its image in $V$
is exactly $\mathfrak w$ by $L$-invariance. In particular
$\mathfrak w$ is rational.

If $\mathfrak w=V$, then $\operatorname{Lie}(M)\cap\mathfrak p=\mathfrak p$.
Indeed a subalgebra of a nilpotent Lie algebra surjecting onto the
abelianization generates each successive lower central quotient by
brackets. Thus $M=J$. Otherwise there is a nonzero rational equivariant
map $\pi:V\to W_k$ annihilating $\mathfrak w$, of the form $1\otimes\ell$
on the indicated summand in \eqref{eq:abmark}. The $W_k$ are pairwise
inequivalent absolutely irreducible representations of $L$, being
external tensor products of symmetric powers of the standard
representation and its dual. Complete reducibility and Schur's lemma
give such a map over $\R$, and the equations on the multiplicity
coordinates to vanish on $\mathfrak w$ are rational. Scale $\pi$
to have integral coefficients on $D$ as above.

Project $J$ to $L\ltimes W_k$ by abelianization and $\pi$. The image
of $M$ has Lie algebra a graph over $\operatorname{Lie}(L)$. By
Whitehead's first lemma the cocycle defining this graph is a coboundary.
Connectedness gives the group
\[
                \{(l,w-lw):l\in L\}
\]
for some $w\in W_k$. Since $M$ contains $S$, the vector $w$ is fixed
by $S$. We have
\[
              W_k^S=\R\,(u^{\mathsf T}D_0v)^k .
\]
Indeed the two independent vector subgroups with $C=I$ allow arbitrary
translations of $u_3$ and $v_3$ when the two leading pairs of coordinates
are nonzero. Invariance therefore removes both variables by polynomial
identity. The simultaneous $\SL_2$ action on a covector and a vector
is transitive on pairs of any prescribed nonzero pairing. Bihomogeneity
then gives the displayed formula, by continuity also at zero pairing.

Write $w=c'(u^{\mathsf T}D_0v)^k$ and let $(l_0,y_0)$ be the image of
$h$. Put $w_0=y_0+l_0w$. The image of $hMh^{-1}$ is the graph
$l\mapsto w_0-lw_0$. Hence $w_0-lw_0$ has integral coefficients for
every $l$ in a finite-index subgroup of $\Gamma_m^2$. These rational
linear equations have a unique solution for $w_0$, because the
subgroup has no nonzero fixed vector in $W_k$. Indeed it contains
a positive power of each elementary generator in each factor and
therefore has the same fixed vectors as $L$ by polynomial dependence
on the one-parameter subgroups. A finite subsystem already has full
rank, so $w_0$ is rational.

It follows that on $hM$ the projected coordinate at $l\in L$ equals
\[
              w_0(u,v)-c'(u^{\mathsf T} Bv)^k,
              \qquad B=lD_0 .
\]
This puts the entire orbit in the lattice translates of the lift
of \eqref{eq:badgraph}. There are only countably many rational
maps $\pi$ to consider, and the null set permits every real $c'$.
Their union is null for the descended measure, so almost every
ergodic component has $M=J$. This proves \eqref{eq:muhaar}.

\subsection{Conclusion of the replacement argument}
\begin{proof}[Completion of the proof of Proposition~\ref{prop:nil}]
Take a common subsequence for the finitely many residue matrices
modulo $m$. In \eqref{eq:mulimit} the restriction $A\in[X]^{3\times3}$
corresponds to the fixed box $(0,1]^9$, with $\lambda_0$-null
boundary. Apply \eqref{eq:phi} and \eqref{eq:muhaar} for each residue.
Integrating the nine evaluations of \eqref{eq:themark} gives the
product of the nine individual Haar averages \eqref{eq:nilmeanform}
by the surjectivity of the evaluation homomorphism. Summing over
residue matrices and applying Proposition~\ref{prop:count} to the
resulting continuous functions on the box yields
$T_N(f)-T_N(h_X)\to0$. Together with \eqref{eq:nilmeans} this gives
both assertions.
\end{proof}

\section{The criterion and the formula for arbitrary weights}\label{sec:sharp}
\subsection{Sufficiency of the progression tests}
We first prove the sufficiency assertion of Theorem~\ref{thm:sharp}.
Suppose that \eqref{eq:weak} holds and that for some sequence of
other weights $|T_N(f)|$ stays above some $\epsilon>0$ along
a subsequence. All one-variable norms and inner products in this
paragraph, except $U^3$, use probability measure on $[X]$.

Over all further subsequences and all nine-tuples of polynomial
nilsequences $g=(g_{ij})$ as in Section~\ref{sec:marked}, let $a_0$
be the infimum of the limiting values of
\[
                   \sum_{i,j}\|f_{ij}-g_{ij}\|_2^2 .
\]
Allow any fixed uniform bound on the family and pass to subsequences
where the limit exists. Projection to the closed unit disk shows
that the infimum is unchanged if the approximations are $1$-bounded.
For $\tau>0$, choose such a tuple with limit at most $a_0+\tau^2$.
For each entry on every further subsequence and any $1$-bounded
polynomial nilsequence $k_X$,
\begin{equation}\label{eq:orth}
      \limsup_X|\langle f_{ij}-g_{ij},k_X\rangle|\le\tau .
\end{equation}
Otherwise pass to a subsequence on which the inner products converge
to $b$ with $|b|>\tau$. With the inner product linear in its first
argument, replacing $g_{ij}$ by $g_{ij}+b k_X$ improves the limiting
sum of squares by at least $|b|^2$, after passing to a further
subsequence. Sums of these nilsequences are allowed, by products
of their nilmanifolds.

For every fixed $\rho>0$, if $\tau$ is sufficiently small in terms
of $\rho$, \eqref{eq:orth} implies
$\limsup_X\|f_{ij}-g_{ij}\|_{U^3}\le\rho$ at every position.
Indeed apply the Green--Tao inverse theorem for $U^3$ to
$(f_{ij}-g_{ij})/2$ \cite[Section 12]{GT}, using the interval
formulation $\mathrm{GI}(2)$ recorded in \cite[Conjecture 1.2
and item (iii) following it]{GTZ}. The two normalizations differ
by a bounded factor as explained in Section~1. A failure of the
asserted norm bound gives, on a subsequence, a correlation bounded
below in terms of $\rho$ with a $1$-bounded nilsequence on one of
a fixed finite list of connected simply connected two-step models,
with a uniformly Lipschitz observable. Such a sequence is among the
tests in \eqref{eq:orth}, by the polynomial group law in exponential
coordinates, giving the required contradiction.

By Theorem~\ref{thm:u3}, choose $\rho$ sufficiently small in terms
of $\epsilon,N$ to ensure
\[
                 \limsup_X |T_N(f)-T_N(g)|<\epsilon/2.
\]
Indeed telescope the nine differences, dividing the differing
weight by two and choosing a sufficiently large fixed $Y$ before
$\rho$. Apply Proposition~\ref{prop:nil} to $g$ and write $h_X$
for its tuple of means. Let $h_{*,X}$ denote the mean at the
distinguished entry, with corresponding $f_*,g_*$. It is an
admissible test in \eqref{eq:orth}, by the two circle coordinates
$(a/m,a/(2X))$ modulo one and continuous interpolation of the
observable. Equations \eqref{eq:weak} and \eqref{eq:nilmeans}
give, by step approximation on each fixed residue class,
\[
 \langle f_*,h_{*,X}\rangle=o(1),\qquad
 \langle g_*-h_{*,X},h_{*,X}\rangle=o(1).
\]
It follows that $\limsup\|h_{*,X}\|_2^2\le\tau$. By
\eqref{eq:nilreplace} and \eqref{eq:fixedentry},
\[
       \limsup_X|T_N(g)|=\limsup_X|T_N(h_X)|\ll_N\sqrt\tau.
\]
The constant is independent of the nilmanifolds and of $m$. Taking
$\tau$ sufficiently small gives a contradiction. This proves
sufficiency, uniformly over the remaining weights.

\subsection{The limiting functional}
Set $\mathcal K=[0,1]\times\widehat\Z$, with probability $\beta$
the product of Lebesgue and Haar measures. Write
$\iota_X(a)=(a/X,a)$, using the natural embedding of the integers.
The law of $\iota_X$ on $[X]$ tends weakly to $\beta$ by counting
on intervals in fixed residue classes. On $\mathcal K^9$ set
\begin{equation}\label{eq:measure}
       d\mu_N=C_N\,1_{(0,1]^9}(B)\,d\lambda_0(B)\,d\nu_N(A),
       \qquad z_{ij}=(B_{ij},A_{ij}).
\end{equation}

\begin{lemma}\label{lem:marginal}
Each one-coordinate marginal of $\mu_N$ is equivalent to $\beta$
and has bounded density with respect to it, with bound depending
only on $N$. Any one coordinate is a measurable function of the
other eight almost everywhere for $\mu_N$.
\end{lemma}
\begin{proof}
The upper bound follows from \eqref{eq:fixedentry} and
\eqref{eq:fixedcount} by testing on intervals and residue classes.
For the real lower assertion, at each $t\in(0,1)$ take a first row
$(t,1/2,1/2)$, a second row equal to the first, and a third positive
interior row independent of it. The first entry map is a submersion
there on the smooth rank-two manifold, by varying both identical rows.
A local product chart gives a positive lower density in a neighbourhood
of $t$. Symmetry treats every position.

For the finite lower assertion take, for the first coordinate, the
positive-probability lattice represented by
$\operatorname{diag}(1,1,N)$. The first column under the random left
action modulo $m$ is uniform among primitive vectors. Each prescribed
first entry has at least $m^2\prod_{p\mid m}(1-p^{-2})$ choices of
the last two entries giving a primitive vector, hence probability
$\gg1/m$. This gives domination of Haar measure on cylinders, and
then on Borel sets. Even permutations send any position to the first.

The real cofactor at the chosen entry is nonzero almost everywhere
by the small-minor bound for $\lambda_0$. Over $\Q_p$ the matrices
are invertible. Conditional on the chosen lattice, a sample is
$gA_j$ with $g$ Haar on $\SL_3(\Z_p)$. The relevant entry of
$A_j^{-1}g^{-1}$ is a nonzero fixed row applied to a uniform
primitive column over $\Z_p$. This vanishes with probability zero,
since the column law is additive Haar measure conditioned on
primitivity. Hence the cofactor is nonzero at every prime
simultaneously almost surely. Solving the determinant equation
by division, with right side zero over $\R$ and $N$ over each
$\Q_p$, gives the asserted measurable recovery.
\end{proof}

\begin{theorem}[Arbitrary products]\label{thm:model}
Suppose along a sequence, for all nine positions,
\begin{equation}\label{eq:limitweight}
 X^{-1}\sum_{a=1}^X f_{ij}(a)\delta_{\iota_X(a)}
                        \ \longrightarrow\ h_{ij}\,d\beta
                  \quad\text{weakly}.
\end{equation}
Then
\[
                 T_N(f)\longrightarrow
                \int_{\mathcal K^9}\prod_{i,j}h_{ij}(z_{ij})\,d\mu_N .
\]
Such a subsequence with $|h_{ij}|\le1$ exists for any sequence of
$1$-bounded tuples.
\end{theorem}
\begin{proof}
Existence follows by weak compactness on the compact metric space
$\mathcal K$ and domination by the unweighted empirical measures
converging to $\beta$.

For every $\epsilon>0$, sufficiency in Theorem~\ref{thm:sharp}
gives an $R$ such that for large $X$, if at one position
$\max_{q\le R}D_q\le1/R$, with that weight $2$-bounded and the
others $1$-bounded, the sum has modulus at most $\epsilon$.
Otherwise a countersequence with $R\to\infty$ contradicts sufficiency
after rescaling. Take $m$ a multiple of every $q\le R$ with $m>4R$.
Replace each $f_{ij}$ by its empirical averages in cells given by
a residue modulo $m$ and one of the real intervals
$((k-1)/m,k/m]$. Use zero on empty cells. Each difference has
$D_q\le2/m+2/X$ for $q\le R$, as only one real interval can be
incomplete in the prefix. Telescoping costs at most $9\epsilon$.

At fixed $m$ the averages converge to the cell averages of $h_{ij}$
against $\beta$, by \eqref{eq:limitweight} and the null cell
boundaries for the dominating limit measure. Proposition~\ref{prop:count}
on the finitely many products of cells evaluates the limit for these
averages as the integral of their product against $\mu_N$. Let
$m$ tend to infinity through factorials. The cell averages converge
in $L^1(\beta)$ to $h_{ij}$ by approximation with continuous functions.
Lemma~\ref{lem:marginal} permits passage to the product integral.
Finally let $\epsilon\to0$.
\end{proof}

\subsection{Necessity of the progression tests}
Suppose that the uniform cancellation of Theorem~\ref{thm:sharp}
holds. On any subsequence extract a weak limit $h\,d\beta$ at
the specified entry. For the other eight entries take arbitrary
continuous $1$-bounded functions of $\iota_X(a)$. By
Theorem~\ref{thm:model}, $h(z_*)$ integrates to zero against every
product of continuous functions of these eight entries. Their span
is uniformly dense in the continuous functions of those entries,
so the corresponding conditional expectation of $h(z_*)$ vanishes.
By Lemma~\ref{lem:marginal} this variable is itself measurable with
respect to those entries, hence vanishes almost everywhere, and
$h=0$ almost everywhere for $\beta$. Testing on residue classes
intersected with prefix intervals and using a finite mesh in the
endpoint proves \eqref{eq:weak} on the extracted subsequence.
Since every subsequence admits this conclusion, necessity follows.

\section{The linear Fourier bound}\label{sec:fourier}
We prove the remaining assertion \eqref{eq:fourierbound}.
By permutations take the distinguished entry to be $(1,1)$.
For the moment let $h_{ij}$ be $1$-bounded functions on $\mathcal K$
factoring through residues modulo $m$ and continuous in the real
variable, extended by zero off $[0,1]$. Set
\[
 H_j(\alpha,t)=\E_{a\bmod m}\int_0^1
                h_{1j}(x,a)e(-\alpha a-tx)\,dx,
 \qquad \alpha\in m^{-1}\Z/\Z,\quad t\in\R .
\]
We claim, with a constant independent of $m$, that
\begin{equation}\label{eq:fouriermodel}
 \left|\int \prod_{i,j}h_{ij}(z_{ij})\,d\mu_N\right|
                           \ll_N \|H_1\|_\infty.
\end{equation}

Condition on the two lower rows in both the finite model modulo
$M=m\prod_{p\mid m}p^{v_p(N)}$ and the real model. Write $d,W'$
as in \eqref{eq:firstfibre}, $n_0=N/d$, and $w=u\times v$ in
the real model. Expand the finite first-row equation by additive
characters and the plane integral in \eqref{eq:fixedplane} by
real Fourier inversion. The first-row contribution is
\begin{equation}\label{eq:discreteexp}
 \sum_{q\mid m}\int_\R
     \sum_{b\in(\Z/q\Z)^\times}
       e(b n_0/q)\prod_{j=1}^3 H_j(bW'_j/q,\xi w_j)\,d\xi .
\end{equation}
Here $q=1$ contributes the trivial character. The finite fibre
has size $m^2$, cancelling the normalization from the character
sum and the three averages. Real inversion holds for almost
all $w$, as each coordinate is then nonzero and the convolution
of the three scaled functions has integrable Fourier transform
by Cauchy--Schwarz and Plancherel. We take absolute values
\emph{after} summation over $b$, dropping all lower-row weights.

For fixed $q,d$ the reduction $U=W'\bmod q$ is uniform among
primitive triples, by \eqref{eq:firstfibre}. Its distribution is
unchanged by multiplication by a uniform unit. Introduce this
average, reindex $b$ and invert the unit. With
$P_b(U)=\prod_j H_j(bU_j/q,\xi w_j)$, the inner modulus averaged
over $U$ becomes
\[
 \E_{U\ {\rm prim}}\E_{s\in(\Z/q\Z)^\times}
               \left|\sum_{b\in(\Z/q\Z)^\times} e(s b n_0/q) P_b(U)\right|.
\]
For each $U$ apply Cauchy--Schwarz in $s$, extending the squared
sum to all $s\bmod q$. Orthogonality and the bound
$\gcd(q,n_0)\le n$ for the multiplicity of $b\mapsto b n_0$
give the upper bound
\[
   \left(\frac{nq}{\varphi(q)}\right)^{1/2}
        \E_{U\ {\rm prim}}\left(\sum_b |P_b(U)|^2\right)^{1/2}.
\]
The last expectation of a nonnegative expression is bounded by
$\zeta(3)$ times the unrestricted average over $U\bmod q$.

For $j=2,3$ let
\[
 B_j(r,t)^2=\sum_{\operatorname{den}(\alpha)=r}|H_j(\alpha,t)|^2,
 \qquad b_j(r)=\|B_j(r,\cdot)\|_{L^2(\R)} .
\]
Use $\|H_1\|_\infty$ for the first factor and split according to
the denominators $r_2,r_3$ of $U_2/q,U_3/q$. Each event has
probability at most $r_2r_3/q^2$. The expectation over all $U$
of its indicator times $\sum_b\prod_{j=2,3}|H_j(bU_j/q,\xi w_j)|^2$
is exactly
\[
       \frac{\varphi(q)}{q^2}
                 B_2(r_2,\xi w_2)^2 B_3(r_3,\xi w_3)^2,
\]
since $b$ is a unit. Hence by Cauchy--Schwarz the bound for
this part, including the unit average, is
\[
     \ll_N \|H_1\|_\infty\,q^{-3/2}\sqrt{r_2r_3}
                          \prod_{j=2,3} B_j(r_j,\xi w_j).
\]

The integral in $\xi$ of the last product is at most
$|w_2 w_3|^{-1/2} b_2(r_2)b_3(r_3)$. This geometric factor is
integrable in $u,v\in[0,1]^3$. Enlarge both cubes to centred balls.
By rotational invariance the direction of $w$ is then uniform
on the sphere independently of $|w|$. The radial expectation
of $1/|w|$ is finite by the calculation following
\eqref{eq:fixedplane}, and the integral of
$|\omega_2\omega_3|^{-1/2}$ on the sphere is finite by local
coordinates at the two great circles and their intersections.

Finally $\sum_r b_j(r)^2\le1$ by Plancherel. For $b=b_2,b_3$,
with $b(r)=0$ for $r\nmid m$, we have
\[
 \sum_{q\ge1}q^{-3/2}\left(\sum_{r\mid q}\sqrt r\,b(r)\right)^2
 \le\sum_{r\ge1}b(r)^2 r^{-1/2}
                 \sum_{d\ge1}\frac{\tau(rd)}{d^{3/2}}
 \ll\sum_{r\ge1}b(r)^2 ,
\]
where $\tau$ is the divisor function. Use Cauchy--Schwarz and
$\tau(rd)\le\tau(r)\tau(d)$, then $\tau(r)\ll\sqrt r$.
A last Cauchy--Schwarz in $q$ proves \eqref{eq:fouriermodel}.

Approximate arbitrary $1$-bounded $h_{ij}$ in $L^1(\beta)$ by the
functions just considered. Lemma~\ref{lem:marginal} gives convergence
on the left of \eqref{eq:fouriermodel}. On the right the transforms
converge uniformly, now with $\alpha\in\Q/\Z$, since the Fourier
transform of an $L^1$ function is bounded by its $L^1$ norm.
Here $e(\alpha a)$ on $\widehat\Z$ uses reduction modulo the
denominator of $\alpha$.

On any subsequence extract limits as in Theorem~\ref{thm:model}
and a limit of the supremum in \eqref{eq:fourierbound}. For every
fixed $\alpha\in\Q/\Z$ and $t\in\R$,
\[
 H_1(\alpha,t)=\lim_X\frac1X\sum_{a=1}^X f_{11}(a)
                                    e(-\alpha a-ta/X).
\]
Thus $\|H_1\|_\infty$ is at most that limiting supremum. Applying
\eqref{eq:fouriermodel} proves \eqref{eq:fourierbound} by a
subsequence contradiction, completing Theorem~\ref{thm:sharp}.

\appendix
\section{Fixed determinants in higher dimensions}\label{sec:higherfixed}

The argument extends to every fixed size $n\ge3$ without increasing
the order of the Gowers norm. In this appendix put $d=n-1$,
fix $N\ne0$, and write
\[
 T_{n,N}(f)=X^{-nd}\sum_{\substack{A\in[X]^{n\times n}\\\det A=N}}
                       \prod_{i,j}f_{ij}(A_{ij}).
\]
Let $\lambda_{n,t}$ be the determinant coarea measure at $t$,
with zero mass assigned to rank below $d$ at $t=0$.
Set $I_n=\lambda_{n,0}((0,1]^{{n^2}})$.
For a prime $p$ define the local density
\[
 \beta_{p,n}(N)=
 \lim_{k\to\infty}\frac{p^k
 \#\{A\in((\Z/p^k\Z)^\times)^{n\times n}:\det A=N\bmod p^k\}}
 {|(\Z/p^k\Z)^\times|^{n^2}}.
\]
In the following result the prime assertion is restricted to the
admissible levels.

\begin{theorem}\label{thm:higherfixed}
For every fixed $n\ge3$ and $N\ne0$, the criterion of
Theorem~\ref{thm:sharp} and its Fourier bound hold for $T_{n,N}$
with constants depending on $n,N$. The estimate of
Theorem~\ref{thm:u3} holds with the same $U^3$ norm and the same
exponent $1/4$. If $2^{n-1}\mid N$, the number $P_{n,N}(X)$ of
matrices of determinant $N$ with all $n^2$ entries prime is
\[
 \frac{X^{n(n-1)}}{(\log X)^{n^2}}
 \left(I_n\prod_p\beta_{p,n}(N)
             +O_{n,N}((\log X)^{-c})\right)
\]
for some absolute $c>0$. The leading constant is positive.
\end{theorem}

\subsection{Counting and the local laws}

Let $H_n(s)=\sum_{a_1\cdots a_n=s}a_2a_3^2\cdots a_n^{n-1}$,
the number of index-$s$ sublattices in $\Z^n$. Define
\[
 C_{n,N}=\frac{H_n(|N|)}{|N|^d\prod_{j=2}^n\zeta(j)}.
\]
Use the law $\nu_{n,N,m}$ obtained from a uniform index-$|N|$
row lattice with an oriented basis of determinant $N$ and
a uniform left basis change in $\SL_n(\Z/m\Z)$. The count
\eqref{eq:fixedcount} becomes
\begin{equation}\label{eq:highercountfixed}
 X^{-nd}\!\!\sum_{\substack{\det A=N\\ A/X\in\mathcal B}}
 a(A\bmod m)
 = C_{n,N}\lambda_{n,0}(\mathcal B)\E_{\nu_{n,N,m}}a
                  +O_{n,N,C}(m^{n^2-1}X^{-\eta_n})
\end{equation}
uniformly in the same class of boxes and coefficients.
Here are the details needed near the singular level.
For $R$ consisting of $d$ rows, let $w$ be their signed vector
of maximal minors, so $\det\binom{z}{R}=zw$. The analogue of
\eqref{eq:fixedplane} has plane measure of dimension $d$ and
denominator $|w|$. The locus where $R$ is dependent on the
rank-$d$ orbit has coarea measure zero, by the rank condition
on $R$ and smooth charts on that orbit.

On bounded boxes Gram--Schmidt gives $|w|$ as a product of
perpendicular distances, with normal dimensions
$n,n-1,\ldots,2$. Integrating backwards gives a finite inverse
first moment. If $V$ is the product before the last distance,
the contribution of $|w|\le h$ is bounded by a constant times
$\int V^{-1}\min(1,h/V)$, which is $O_n(h)$ because the
earlier normal dimensions are at least three. A coordinate slab
of width $h$ has mass $O_n(h)$ by integrating all but its row
first, leaving the integrable factor $|u|^{-1}$ for that row $u$.
Translation of the top row by $tw/|w|^2$, after removing
$|w|\le\sqrt{|t|}$, proves the same $O_n(\sqrt{|t|})$
continuity in $t$ as in Section~\ref{sec:fixedcount}.
For a prescribed $d$ by $d$ minor, its ordinary Lebesgue
sublevel volume is $O_n(h)$, by conditioning on $d-1$ rows of
that square block and integrating in its last row. Indeed the
inverse wedge of the first $d-1$ rows is integrable by the same
Gram--Schmidt computation. Splitting at $|w|=\sqrt h$
then gives $\lambda_{n,t}(|D|\le h)\ll_n\sqrt h$ on bounded boxes.

The primitive-vector unfolding of \eqref{eq:fixedhaar} gives
Haar measure on $\SL_n(\R)$ of covolume one equal to
$d\lambda_{n,1}/\prod_{j=2}^n\zeta(j)$.
Changing variables $g\mapsto gA_j/X$ gives volume
$X^{nd}|N|^{-d}\lambda_{n,N/X^n}(\mathcal B)/\prod_{j=2}^n\zeta(j)$.
The proof by smoothing of Proposition~\ref{prop:count} is now
unchanged with index at most $m^{n^2-1}$, the squared bump norm
$O(r^{-(n^2-1)})$, and the uniform spectral estimate of
\cite[Theorem 4.5 and Remark 4.6(iii)]{GN}. For exponent
$\kappa_n>0$ in that estimate choose
$r=X^{-nd\kappa_n/(2(n^2-1))}$. Outer smoothing with the minor
cutoff also gives
\[
 X^{-nd}\#\{A:\det A=N,\ |A_{ij}|\le CX,\ |D|\le hX^d\}
             \ll_{n,N,C}\sqrt h+X^{-\eta_n},
\]
decreasing $\eta_n$ if necessary.

Two elementary bounds will be useful. Fixing the lower $d$ rows
with wedge $w\ne0$ gives at most $O_{n,N,C}(X^d/|w|)$
completions: their row span lattice has index $\gcd(w)\mid N$
in the primitive plane lattice, and its fundamental
parallelotope has diameter $O_{n,C}(X)$. This is
\eqref{eq:completions} in dimension $d$. Fixing just a nonzero
row $v$ gives $O_{n,N,C}(X^{d^2}/|v|)$ completions.
To see this, a rank-$k$ lattice of covolume $\Delta$ has
$O_k((T^k/\Delta)^{k-1})$ ordered bases of lengths at most $T$.
Induct on $k$ by choosing a longest basis vector, of length
between $R$ and $2R$ in a dyadic range. If the range is nonempty,
a basis of lengths at most $2R$ gives a fundamental cell of
diameter $O_k(R)$, hence $O_k(R^k/\Delta)$ possible first vectors.
Projection along a primitive first vector leaves covolume
$\Delta/|v|$ and a basis in dimension $k-1$. By induction there
are $O_k((R^k/\Delta)^{k-2})$ such bases and $O_k(1)$ lifts for
each vector. Sum over $R$ (the case $k=1$ is immediate).
For the prescribed row of a determinant-$N$ matrix, divide by
its content and project along the primitive vector. The remaining
rows project to one of a bounded number, depending on $N,n$,
of lattices of covolume $|N|/|v|$, with $O_{n,N,C}(X/|v|)$
lifts per vector. The claimed estimate follows. Summation on
a coordinate slice gives $O_{n,N,C}(X^{nd-1})$ matrices with
one entry fixed.

The finite law of Section~\ref{sec:local} extends with $D^n$
preimages in the basis description modulo
$mD$, $D=\prod_{p\mid m}p^{v_p(N)}$. In particular the
prime-power laws are independent. The unrestricted density is
\[
 \alpha_{p,n}(N)=\prod_{j=2}^n(1-p^{-j})
 \sum_{a_1+\cdots+a_d\le v_p(N)}p^{-\sum_{i=1}^d i a_i},
\]
with the sum over nonnegative integers, by successive conditioning
on column content. Thus its product is $C_{n,N}$ and
\[
 \beta_{p,n}(N)=\alpha_{p,n}(N)(1-p^{-1})^{-n^2}
                 \nu_{n,N,p}(\mathcal U_p),
\]
where $\mathcal U_p$ requires every entry to be a unit. At $2$,
elimination with the top-left unit pivot gives twice a Haar
$d$ by $d$ Schur complement in $\Z_2$, so
$\beta_{2,n}(N)=2^d\alpha_{2,d}(N/2^d)$ for $2^d\mid N$.
At odd primes choose $B$ invertible with unit entries, possible
since sign vectors span, and take $x$ with unit entries.
The equation $c\det B-y\operatorname{adj}(B)x=(-1)^dN$
has a solution with $c,y$ all units, since two coefficients
(one at $c$ and another at a coordinate of $y$) are units
and two nonzero field elements can sum to any element of an
odd field. The cofactor at $c$ is a unit, giving lifts.
For $p\nmid N$, the probability that some one of a fixed set
$J$ of entries is zero modulo $p$ is $|J|/p+O_n(p^{-2})$:
columns are uniform nonzero vectors and two prescribed zeros
leave a nonzero polynomial equation on the remaining entries.
Consequently $\beta_{p,n}(N)=1+O_n(p^{-2})$ outside the fixed
prime divisors of $N$. The Euler product converges and is positive
on the stated levels. Also $I_n>0$, by choosing independent
positive interior rows and the remaining row a strictly positive
combination lying in the interior.

\subsection{Rational averages and the fourth moment}
We prove the analogue of Proposition~\ref{prop:retained} in
dimension $n$, with the same ranges and the cutoff $|D|\ge hX^d$.
Use $z=(y,c)$ and $R=(B,x)$ as before, with $B$ square of size
$d$ and $\Delta=cD-(-1)^dN$. We assume $n\ge4$ in the following
modifications. Both auxiliary primes are eventually coprime to
$N$. At a prime $r$ require admissible matrices and their inverses
to have denominator dividing $r$ and norm bounded by $K$.

For the first averaging operation use a pencil of lattices.
At $p\mid\Delta$ with $x,y\ne0\bmod p$, let
$x_0=B^{-1}x\in\Z_p^d$ and put
\[
 \Gamma_y=\{v\in\Z_p^d:yv=0\bmod p\},\quad
 \Gamma_x=B\Gamma_y,\quad
 T_{\max}=\Z_p^d+\Z_p x_0/p,\quad
 \Lambda_{\max}=\Z_p^d+\Z_p x/p.
\]
The map $B$ identifies the two-dimensional spaces
$T_{\max}/\Gamma_y$ and $\Lambda_{\max}/\Gamma_x$. Choose one
of their corresponding lines other than that of $\Z_p^d$.
The intermediate unimodular lattices $T,\Lambda$ thereby
specified are extended at other primes by $\Z_\ell^d$.
Choose bounded oriented bases $V\Z^d=T$ and
$U^{-1}\Z^d=\Lambda$, writing the rational lattices with these
local specifications by the same symbols. Apply
\[
 (y,c,B,x)\mapsto(yV,c,UBV,Ux).
\]
The outputs are integral because $BT=\Lambda$ locally at $p$,
$yT\subset\Z_p$ and $x\in\Gamma_x$.
At most one pencil line on either side makes the corresponding
output vector zero modulo $p$: these tests are $yT\subset p\Z_p$
and $x/p\in\Lambda$. At most $O_d(\delta p+1)$ lines on either side
produce a lattice of shortest vector below $\delta$. Multiplying
a short vector by $p$ gives a short integer vector with nonzero
reduction in $\F_p x_0$ or $\F_p x$ respectively, and one
coordinate determines the others in the small box.
Each such vector determines its pencil line. Mahler compactness
(or a reduced basis) gives bounded bases for all remaining lattices,
and there are $O_{n,K}(1)$ choices per lattice.
Thus the degree is $\asymp_n p$.

The operation is reversible on the nonzero-vector domain.
At the output the new $\Gamma_y$ is $V^{-1}\Gamma_y$, by inclusion
and index, and the new $x_0$ is $V^{-1}x_0$. The new maximal
lattice is $V^{-1}T_{\max}$: indeed $x_0/p$ is in $T_{\max}$,
its transformed class is nonzero modulo the standard lattice
because the new $x_0$ is nonzero modulo $p$, and the two maximal
lattices are of index $p$ over that standard lattice.
The same statements on the other side follow by applying $B'$.
Consequently the inverse pencil contains $V^{-1}\Z_p^d$
paired with $U\Z_p^d$, exactly the inverse move.

Distinct lines have dual lattices with intersection
$\Lambda_{\max}^*=\{w\in\Z^d:wx=0\bmod p\}$ (here using
global rational lattices). Exclude centres where this has a
nonzero vector of length at most $K$. Their normalized mass is
$O_{n,N}(p^{-2})$ by the local count for $p\mid\Delta$ and the
uniform nonzero $x$ in that count. The primitive-generator
argument of Section~\ref{sec:fixedmoves} applies inside
$\Gamma_x^*$: in each index-$p$ sublattice a primitive generator
along a rational line is either the original primitive generator
or its $p$-multiple. The latter lies in
$\Lambda_{\max}^*$ since $p\Gamma_x^*\subset\Lambda_{\max}^*$.
A proportional pair from distinct lines would therefore supply
a forbidden short vector. Hence after the first square,
outside the exceptional centres and the $O(p)$ pairs on a
common line, the rows of the two bases $U_1,U_2$ are pairwise
nonproportional.

For the second operation at $q\Vert D$, put
$\Gamma=B\Z^d+q\Z^d$, $J=\Z^d/\Gamma$ and
$T(t)=[Bt/q]$ in $q^{-1}\Gamma/\Gamma$.
The latter map is an isomorphism from $\F_q^d$ by the
Smith form of $B$, and $T(\ker B)=J$.
Here $x$ is outside the image of $B$ modulo $q$ and
$\ell=\ker y$ is a hyperplane avoiding $\ker B$, since $q\nmid N$.
The nonzero $t\in\ell$ give exactly the $q^{d-1}-1$ lines
$\langle[x]+T(t)\rangle$ outside $T(\ell)$ other than $J$.
Choose the corresponding lattice $\Lambda$ and a bounded
basis $U^{-1}\Z^d=\Lambda$ and apply the shear
\eqref{eq:fixedshear}, with $I_d$ in place of $I_2$.
Using $q\Lambda\subset\Gamma\subset\Lambda$ gives both
denominator conditions. At most $O_d((1+\delta q)^{d-1})$
lines have a short vector, by projecting the hyperplane
$\Gamma\bmod q$ onto $d-1$ coordinates and counting short
integer vectors. Thus the degree is $\asymp_n q^{d-1}$ with
$O_{n,K}(1)$ choices per $t$. As in dimension three,
$\Gamma'=U\Gamma$ and $\ker B'=T^{-1}(\Lambda/\Gamma)$
modulo $q$, proving reversibility with $U^{-1},-t$ and
showing that the degree depends only on $R,\ell$, even
without an actual completion $z$.

The reversal identity \eqref{eq:fixedreverse}, both selectors,
and the two Cauchy--Schwarz steps \eqref{eq:fixedfirst} and
\eqref{eq:fixedsecond} now apply. There are $O_n(p^{4d^2})$
formal first pairs and their first-step exceptional contribution
is $O_{n,N}(\sum_p p^{-2})$. For a remaining pair, keep the
notation of \eqref{eq:fixedpair}, with $r,j\le d$ for the
row and top-left column indices, and $b_{in}=e_n$.
The second averaging fixes the first $d$ top-row entries.
Record $\ell,z\bmod m,\xi$ as in that proof, with mesh
$\tau=p^{-100d^2}$ and $m=p^{O_n(1)}$.
There are $q^{d-1}p^{O_n(1)}$ records. Each $H_{q,\beta}(R)$
has $O_n(q^{d-1})$ active summands of the form
\eqref{eq:fixedsummand}, with denominator $q^{d-1}$ in place
of $q$, and all coefficients have period $mq^{O_n(1)}$.
Indeed the pencil and shear membership and degrees are finite
congruence tests with bounded powers of the moving primes as
moduli. The mesh error is $O(\tau)$ pointwise.
No exceptional hyperplanes are needed in this dimension.

Use the completion bound on $|D|\ge hX^d$ and a smooth box
majorant in $nd$ variables to obtain the higher-dimensional
versions of \eqref{eq:fixedprojection} and
\eqref{eq:fixedfourth},
\[
 |I|^2\ll_{n,N}\tau^2\log Y+h^{-1} Z,\qquad
 Z^2\ll_n(\log Y)\sum_{q,\beta}
          \mathcal A(1_{\mathcal D_q}|H_{q,\beta}|^4).
\]
Here $\mathcal A$ is the ordinary normalized smooth box average
on lower rows, $Z=\sum_q\mathcal A(1_{\mathcal D_q}
\max_\beta|H_{q,\beta}|^2)$, and
$\mathcal A(1_{\mathcal D_q})\ll_n 1/q$.
The fourth moment is sufficient, as follows.

At a fixed record and $R$ there are $O_n(q^{2(d-1)})$
quadruples with no singleton $t$. Their contribution after
normalization, summation over records and the factor $1/q$
is $p^{O_n(1)}O_n(q^{-d})$. Also exclude four distinct
collinear integer representatives $t$. Choose the first in
$O(q^{d-1})$ ways, the primitive direction of maximum norm $s$
in $O_d(s^{d-1})$ ways and three steps in $O((q/s)^3)$ ways.
Summing $s\le q$ bounds the number by
$O_d(q^{2d-1}\log q)$ for $d\ge3$. With the fourth-power
normalization and record count their contribution is bounded by
$p^{O_n(1)}O_n(q^{1-d}\log q)$. Both bounds are summable with
a power saving in the smallest $q$, beating any fixed power of $p$.

Choose a singleton $t_*$ in each remaining quadruple with
matrix $U_*$. At column $v_*=h_{t_*}e_n$ the rows form two bases
$a_r=u_{1r}U_*$, $b_r=u_{2r}U_*$ of $\Q^d$.
We isolate $a_1Rv_*$. The other same-column rows lie in three
subspaces missing $a_1$:
\[
 \langle a_2,\ldots,a_d\rangle,\qquad
 \langle b_j:j\ne j_0\rangle,\qquad \langle b_{j_0}\rangle ,
\]
where $j_0$ is a nonzero coefficient of $a_1$ in the second
basis. The final line misses $a_1$ by the first-step separation.
On the column side every other form is in the hyperplane
$v_n=0$ or at one of at most three other shear columns.
These latter columns can be covered by two subspaces missing
$v_*$, by taking a pair whose span misses $v_*$ and the line
of the remaining point when there are three. The excluded
collinear case is precisely what guarantees such a pair.
Pair the three row and column constraints and take rank-one
directions annihilating each pair, but nonzero on $a_1Rv_*$.
All rational heights are $M^{O_n(1)}$ by solving fixed-size
linear systems. Each competing factor is constant in at least
one of these three directions. Lemma~\ref{lem:fixedsmooth}
works in $nd$ variables by the identical cyclic embedding,
smooth Fourier expansion and three Cauchy--Schwarz steps.
Each term is $M^{O_n(1)}e^{-Y}$, including the number of formal
tuples. This beats every power of $p^{-1}$ since $v<1$.
As $h^{-1}\le Y^C$ and the mesh term $\tau\sqrt{\log Y}$
is negligible compared with $p^{-(4d^2+8)}$, we get
$|I|\ll_{n,N,C}p^{-(4d^2+8)}$.
Summing first pairs and using the first exceptional contribution
gives the retained estimate $O_{n,N,C}(\exp(-Y^{1/8}/4))$,
as required.

\subsection{The sieve and the prime result}
The local counts used to remove the retained-set restrictions
have the same main coefficients in every dimension.
For $p\mid\Delta$, $B$ must be invertible and $c$ is determined,
while $y$ lies in the annihilator of $B^{-1}x$. There are
$p^{d^2}+O_n(p^{d^2-1})$ choices of $B$ and
$p^d+O_n(p^{d-1})$ generic choices of $x$, with
$p^{d-1}+O_n(p^{d-2})$ choices of $y$ even with the unit
condition if $B^{-1}x$ has at least two nonzero coordinates.
The excluded zero-vector cases have probability $O_n(p^{-d})$.
For $q\Vert D$, rank-$d-1$ blocks number
$q^{d^2-1}(1+O_n(q^{-1}))$, of which a proportion
$1-O_n(q^{-1})$ have all entries and both null vectors unit
coordinatewise (by invariance of the uniform rank law).
Take $x$ outside the image and solve the linear determinant
equation for $y$, leaving $c$ free. The proportion excluded by
unit restrictions is $O_n(q^{-1})$ because the equation for
$y$ uses at least two unit coefficients for these generic
blocks. Lifts of $B$ are free since the determinant differential
has a unit $y$-component, and precisely a proportion $1-1/q$
of rank-$d-1$ blocks lift to exact valuation one.
Thus both auxiliary probabilities are $1/p+O_n(p^{-2})$
at their respective primes, under either the unrestricted
law or the all-unit conditional law.

Apply the fundamental lemma as in Section~\ref{sec:sieve},
now of dimension $n^2+1$, with level $X^\delta$ for
$2n^2\delta<\eta_n$. The accumulated remainders from
\eqref{eq:highercountfixed} are a negative power of $X$.
The two missing-prime conditions cost $O_{n,N}(Y^{-1/4})$
by \eqref{eq:mertens}, as does the minor cutoff with
$h=Y^{-4}$. This proves the quantitative estimate.

For primes put $Y=(\log X)^\kappa$ with the same absolute
$\kappa$ as in Section~\ref{sec:sieve}, and use
$h=(\log X)^{-2(n^2+2)}$. The weighted minor loss is then
$O_{n,N}((\log X)^{-2})$. For a mixture of $j$ truncated
von Mangoldt weights and $n^2-j$ Cram\'er weights the sieve
product is
$\asymp_{n,N}(\log z)^{-j}(\log Q)^{-(n^2-j)}$.
At every auxiliary prime the roughness requirement is
all-unit, giving the additional factor $O_n(Y^{-1/4})$
for absence of either eligible prime. This exactly offsets
the pointwise logarithmic weight bounds in the omission
estimate. On the retained set the stretched-exponential gain
beats $(\log X)^{n^2}$. The same $U^3$-norm estimate of Leng \cite[Proposition 1.3]{GP} therefore gives telescoping
replacement of all $n^2$ prime weights by Cram\'er weights.
The sieve evaluation of the latter product uses
\eqref{eq:highercountfixed} and gives $I_n\prod_p\beta_{p,n}(N)$.
Finally the prescribed-entry bound proved above permits removal
of small entries (below $X/(\log X)^{n^2+2}$), prime powers,
and logarithmic weights exactly as before. This proves the
prime assertion with an absolute logarithmic exponent.

\subsection{The sharp criterion in size \texorpdfstring{$n$}{n}}
For completeness, the nilsequence argument has the following
changes. Write $L=\SL_n(\R)^2$, $D_0=\operatorname{diag}(I_d,0)$,
and let $H$ be the stabilizer of $D_0$:
\[
 H=\left\{\left(\begin{pmatrix}C&a\\0&(\det C)^{-1}\end{pmatrix},
                 \begin{pmatrix}C&0\\ b^{\mathsf T}&(\det C)^{-1}\end{pmatrix}
           \right): C\in\GL_d(\R),\ a,b\in\R^d\right\}.
\]
It is unimodular by the reciprocal actions on the two radicals.
Its subgroup $S$ with $C\in\SL_d$ is generated by unipotents.
For Mautner use paired diagonal matrices with exponents
$\lambda_1,\ldots,\lambda_d,0$ pairwise distinct and sum zero.
Every elementary root in either factor contracts in one time
direction. The lift of the marked measure has finite Haar
projection by \eqref{eq:highercountfixed}, so its $S$-ergodic
components project onto the full base. In the notation of
Section~\ref{sec:marked} the spaces $W_k$ are now bihomogeneous
polynomials in two $n$-vectors. The two radicals remove
$u_n,v_n$ from any $S$-invariant polynomial, and diagonal
$\SL_d$ is transitive on vector--covector pairs of fixed nonzero
pairing. Thus $W_k^S=\R(u^{\mathsf T}D_0v)^k$.
The rational graph exclusion of that section applies verbatim
(the representations remain absolutely irreducible, pairwise
inequivalent, and $\pi_1(\SL_n(\R))$ is finite).
For its null-set assertion use the wedge cutoff on the first
$d$ rows instead of the cross product on the first two.
The completion bound supplies the same domination of the
two-coordinate empirical Weyl measure. Exhaust the rank-$d$
orbit by these cutoffs. Evaluation of the mark at all
$n^2$ pairs is surjective by the same monomials $u_i^kv_j^k$.
This proves nilsequence replacement in size $n$.

The inverse theorem and approximation in Section~\ref{sec:sharp}
now give sufficiency and the full limiting functional with
measure $C_{n,N}\lambda_{n,0}\otimes\nu_{n,N}$ on the cube.
The one-entry bound gives bounded marginal densities.
For the real marginal lower bound take two identical positive
interior rows and $n-2$ additional rows so the rank is $d$.
Vary the specified entry simultaneously in the repeated rows.
For the finite marginal lower bound use the lattice represented
by $\operatorname{diag}(1,\ldots,1,N)$ and uniform primitive
first column, giving mass $\gg_n1/m$ for each specified
coordinate. Real maximal cofactors are nonzero almost everywhere
by the minor bound, and $p$-adic cofactors by the same inverse
matrix argument as in Section~\ref{sec:sharp}. Hence recovery
from the other $n^2-1$ coordinates and the necessity proof apply.

For the Fourier assertion of Section~\ref{sec:fourier}, the
first-row finite fibre has size $m^d$ and the divided signed
minor vector is uniform primitive modulo $m$ conditional
on its content. Perform the common unit average and orthogonality
in the first-row character sum as before, then use $|H_j|\le1$
for $j\ge4$ inside the squared sum. Passing to unrestricted
vectors now costs at most $\zeta(n)$. The bound for
the remaining two frequencies is still
$q^{-3/2}\sqrt{r_2r_3}$ times the distinguished Fourier supremum
and $B_2(r_2,\xi w_2)B_3(r_3,\xi w_3)$.
The same divisor sum converges. The real factor
$|w_2w_3|^{-1/2}$ is integrable: on centred balls the direction
of the wedge is uniform on $S^{n-1}$ independently of its norm,
the inverse norm is integrable by Gram--Schmidt, and the angular
factor is integrable at the two coordinate great spheres and
their intersection. Passage to weak limits is unchanged.
This proves the remaining assertions of Theorem~\ref{thm:higherfixed}.

All constants in the argument may depend on the fixed $N$.
In particular, the completion bound uses its fixed divisor
bound. We make no uniform assertion here about levels $N$
growing with $X$.\\

\hfill\texttt{nempnettthrubwell1@gmail.com}

\end{document}